\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \pdftrailerid{}
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \DeclareFontEncoding{T5}{}{}
  \DeclareFontSubstitution{T5}{lmr}{m}{n}
  \DeclareUnicodeCharacter{1EC5}{{\fontencoding{T5}\selectfont\symbol{185}}}
\fi
\usepackage[paper=a4paper,textwidth=160mm,textheight=249mm,centering,headsep=14pt,footskip=24pt]{geometry}
\usepackage{amssymb,mathtools,enumitem,xcolor,tikz}
\usepackage{microtype}
\ifPDFTeX
  \DeclareMicrotypeSet[protrusion,expansion]{prose}{encoding=T1,family={rm*,sf*},shape={n,it,sl}}
  \UseMicrotypeSet[protrusion,expansion]{prose}
\fi
\definecolor{navy}{HTML}{153D54}
\definecolor{teal}{HTML}{006258}
\definecolor{copper}{HTML}{954012}
\tikzset{branch/.style={line width=.74pt,draw=navy,line cap=round},
 vertex/.style={circle,fill=navy,inner sep=1.7pt},
 origin/.style={circle,draw=navy,fill=white,inner sep=1.9pt,line width=.7pt}}
\newmarks\sectiontitles
\newcommand{\marktitle}{\marks\sectiontitles{\thesection.\enspace\currentheading}}
\newcommand{\heading}[1]{\section{#1}\def\currentheading{#1}\marktitle}
\newcommand{\subheading}[1]{\subsection{#1}\marktitle}
\makeatletter
\def\ps@articleheads{%
 \def\@evenhead{\normalfont\small\thepage\hfil\scshape
   Rank loss and progressive extensions\hfil\hphantom{\thepage}}%
 \def\@oddhead{\normalfont\small\hphantom{\thepage}\hfil
   \scshape\firstmarks\sectiontitles\hfil\normalfont\thepage}%
 \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\usepackage[unicode,colorlinks,linkcolor=navy,citecolor=teal,urlcolor=navy,
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Rank loss and progressive extensions at bounded matroid depth},
 pdfauthor={Lucas Wolff},pdfsubject={Matroid theory and parameterized algorithms},pdflang={en}}
\setlist[enumerate]{leftmargin=*,label={\textup{(\roman*)}},itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\roomfor}[1]{\par
  \ifdim\pagegoal<\dimexpr\pagetotal+#1\baselineskip\relax\newpage\fi}
\newcommand{\sm}{\smallsetminus}
\newcommand{\res}{\mathbin{|}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\PP}{\mathcal P}
\newcommand{\GG}{\mathcal G}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\kk}{\mathbb K}
\newcommand{\ax}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\od}{\mathbin{\dot\cup}}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
\title[Rank loss and progressive extensions]{Rank loss and progressive extensions\\at bounded matroid depth}
\author{Lucas Wolff}
\date{}
\begin{document}
\ifPDFTeX\pdfinterwordspaceon\fi
\raggedbottom
\pagestyle{articleheads}
\begin{abstract}
How much rank must a matroid lose in a quotient of
contraction$^*$-depth at most $h$? We describe all minimizers by
their weak-order maximal elements. Each gives one tree and a short
list of rank tests for its lower set among quotients of the same
rank. At loss one this describes all progressive single-element
extensions, with sharp bounds on the number of closure tests.

In every representation the minimum loss $a$ is the least dimension
one must project out. The maximal quotients index the geometric
irreducible components of the space of optimal kernels. We give a
dimension formula with sharp bound $ah$ and count the finite-field
points on each component, even if none realizes its maximal quotient.

One small restriction preserves all the maximal quotients and tests
membership in each lower set. With an independence oracle we lift
their trees to list all maxima in fixed-parameter time in $h+a$.
For representable matroids we determine the worst-case list length
up to constants in the exponent.
\end{abstract}
\maketitle

\heading{Introduction}\label{sec:intro}

Start with a basis of the row space of a matrix with labelled
columns. We may change this basis and discard some of its rows.
We want to arrange the remaining rows in a shallow rooted forest
so that the support of each column lies on one chain. How many
dimensions must we discard, and which projections attain the minimum?

For example take two triangles with a common column, represented by
$u,x,u+x,y,u+y$ for independent $u,x,y$. To have just one level
of rows, discarding one dimension suffices. The only possible kernel
is the line of $u$. If we keep only the first triangle the minimum
remains one, but every line in its plane now works. Even the
maximal rank pattern changes (Example~\ref{ex:triangles}). This
distinction between preserving a value and recovering its solutions
is central to the paper. Figure~\ref{fig:twotriangles} shows the
two row arrangements.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[branch] (0,0)--(-1.34,-.83) (0,0)--(1.34,-.83);
 \draw[copper,line width=1.12pt] (0,.76)--(0,0);
 \node[origin] at (0,.76){};
 \node[vertex,label=right:{$u$}] at (0,0){};
 \node[vertex,label=below:{$x,\ u+x$}] at (-1.34,-.83){};
 \node[vertex,label=below:{$y,\ u+y$}] at (1.34,-.83){};
 \node[anchor=east,text=copper] at (-.1,.39){$u^*$};
 \node[above left,text=teal] at (-.66,-.4){$x^*$};
 \node[above right,text=teal] at (.66,-.4){$y^*$};
 \draw[branch,->] (2.16,-.25)--(5.2,-.25)
          node[midway,above,black]{project along $u$};
 \begin{scope}[xshift=7.36cm]
  \draw[branch] (0,0)--(-1.34,-.83) (0,0)--(1.34,-.83);
  \node[origin,label=above:{$u$}] at (0,0){};
  \node[vertex,label=below:{$x,\ u+x$}] at (-1.34,-.83){};
  \node[vertex,label=below:{$y,\ u+y$}] at (1.34,-.83){};
  \node[above left,text=teal] at (-.66,-.4){$x^*$};
  \node[above right,text=teal] at (.66,-.4){$y^*$};
 \end{scope}
\end{tikzpicture}
\caption{The dual basis rows $u^*,x^*,y^*$ label the edges.
The column labels sit at vertices, with the root hollow.
Discarding the common row makes $u$ a loop. Each remaining branch
supports a parallel pair.}
\label{fig:twotriangles}
\end{figure}

We use contraction$^*$-depth $\delta$ in the edge-count convention
of depth-decompositions \cite{KKLM,BKL}. See
\cite[Theorem~4.13]{BHJP} for comparisons of depth conventions, and
\cite{Matrix,BKKPS} for row operations and matrix depth.
For a matroid $M$ of rank $R$ on $E$ let $a_h(M)$ be the least
loss $R-p(E)$ among quotients $p$ of depth at most $h$.
A quotient can only reduce rank increments. We order the minimizers
by pointwise rank and write $\PP_h(M)$ for their maximal elements,
called \emph{maxima} for short. They can be incomparable.
The minimum is zero precisely when $\delta(M)\le h$. Already at
$h=1$ a direct sum of triangles requires one lost rank per summand.

\subheading{Results}
Two structural facts underlie the results. A fixed tree admits a
greatest quotient (Theorem~\ref{thm:greatest}). At a split, shared
rank can be paid for partly in height and partly in loss. This
rule holds at every compatible split of an optimum
(Theorem~\ref{thm:split}).

\begin{enumerate}
\item \emph{Quotients and kernels.} Write $a=a_h(M)>0$.
For each $p\in\PP_h(M)$ one tree works for every quotient of the
same rank below $p$. The lower set is specified by $O(a(h+1))$
positive loss tests using altogether at most $2a2^h$ labels.
In a representation $a$ is the minimum dimension to project out.
The optimal kernels form a closed subset of a Grassmannian.
Its geometric components correspond bijectively to $\PP_h(M)$,
and we give a tree formula for their dimensions, at most $ah$,
and a polynomial counting the rational points of each component
over finite fields (Theorems~\ref{thm:tests} and~\ref{thm:geometry},
Proposition~\ref{prop:pointcount}). The size of their union can
depend on the representation (Proposition~\ref{prop:overlap}).

\item \emph{All progressive extensions.} A new nonloop is progressive
if contracting it lowers the original depth $d$. For $d>0$ this is
the one-rank case at $h=d-1$. A canonical list of incomparable
vector spaces of dimensions at most $d$ gives, after removing zero,
exactly the progressive vectors in every representation. The abstract
description needs no field. One conjunction of at most $d$ positive closure tests
per maximum suffices. We determine the sharp count as a function
of the dimension and $d$ (Theorems~\ref{thm:profiles} and~\ref{thm:one}).

\item \emph{Simultaneous lifting.} One restriction to $2^{O(h+a+1)}$
labels preserves the minimum loss. Its maxima lift uniquely to
maxima of $M$. For \emph{every} quotient of loss $a$, comparison
with each lifted maximum can be made on the restriction alone
(Theorem~\ref{thm:restriction}). Consequently the same restriction
preserves all the closed families of kernels and their intersections
(Corollary~\ref{cor:fixedspace}).

\item \emph{Enumeration.} At budget $k$ we list all maxima
or give a minor-minimal failure. The deterministic time on $n$
labels with independence access is
\[
           2^{O(2^h(1+k\log_2(k+1))+k^2)}(n+1)^{O(1)} .
\]
The $k^2$ term can be omitted for representable inputs even without
a matrix. Construction takes $2^{O((h+k+1)^2)}(n+1)$ rank queries.
At height one the companion algorithm \cite[Theorem~11]{Packing}
lets us omit $k^2$ for all matroids and reduce the rank-query bound
to $2^{O(k\log_2(k+2))}(n+1)$. For independence queries add
$O((k+1)2^h(n+1)\log_2(n+2))$ to either query bound. All tests together
use just $2^{O(h+k+1)}$ distinct labels. For $a,h\ge1$ the largest list size among
representable matroids is $2^{\Theta(2^h a\log_2(2a))}$, already
attained in order of growth by circuits over any field
(Proposition~\ref{prop:many}, Theorems~\ref{thm:length}
and~\ref{thm:oracle}).
\end{enumerate}

\subheading{Relation to earlier work}
Gajarský, Pekárková and Pilipczuk \cite{GPP} studied progressive
vectors via a small restriction of full depth. Every progressive
nonloop is spanned by such a restriction, since otherwise contracting
it leaves the restriction unchanged. We seek a simultaneous
description of the extensions themselves, including over infinite
fields. The rational counting distinction is explained in
Remark~\ref{rem:rational}.

The edge extension of Briański, Kráľ and Lamaison \cite{BKL}
already supplies a matroid underlying our fixed-tree construction.
We identify its extremal property by a rank formula, then compare
the answers from different trees. The one-element description
connects to modular cuts \cite{Crapo,GGW} and Higgs lifts
\cite{Higgs,BS}. The individual geometric components become
interval positroid varieties in suitable coordinates
\cite{Knutson,KLS}.

The companion paper \cite{Packing} replaces the packing section
of an earlier draft. It builds on Zhou's conflict graph \cite{Zhou}
for packing reductions, labelled listing and graph applications.
Both papers use the height-one duality with circuit packing
(Section~\ref{sec:stars}) and a quadratic Deza--Frankl argument
(Appendix~\ref{sec:move}). The companion's pairing example specializes
Proposition~\ref{prop:many} to height one. Only the sharper height-one
bounds for arbitrary matroids use the companion algorithm.

We build on the author's earlier oracle algorithm \cite{Oracle}
for ordinary depth and one optimal tree, giving proofs of the shared
steps. A restriction that tests progression of a
given extension does not by itself show that maximal extensions
on the restriction lift. Section~\ref{sec:transport} proves the
order correspondence. Sections~\ref{sec:listing}--\ref{sec:guide}
separate list length from the cost of oracle access.
Appendices~\ref{sec:move} and~\ref{sec:rank} treat the small
restriction and rank access.
Sections~\ref{sec:trees}--\ref{sec:examples} can be read independently
of the algorithm, apart from the use of the list bound in
Theorem~\ref{thm:length} for the upper bound in Corollary~\ref{cor:vectors}.

For works listed with an arXiv version, we use the numbering in
that version's PDF.

\section*{Methodology}
\marks\sectiontitles{Methodology}\nobreak
The author began the wider computational complexity project in September
2026 with GPT-6~Astra and continued it in November with GPT-6.2~Astra and
in December with GPT-6.3~Astra. The author helped shape the initial ideas
and later changes of direction, coordinated independent AI reviews and
worked on the clarity and coherence of the exposition.

GPT-6.3~Astra and Gemini~4~Neon contributed extensively to drafting and
revising this paper, reviewing the mathematics and checking the
literature. The conic example after Theorem~8.3 grew out of an AI review.
The \href{https://github.com/LucBefpon/progressive-extensions/tree/v1.0.0}{GitHub supplement}
tests lifting, enumeration and point counts on selected instances.
No proof relies on these checks.

\heading{The greatest quotient for a tree}\label{sec:trees}

All matroids are finite. Write $r=r_M$, $R=r(E)$ for the rank
function and total rank of $M$ on $E$, and $U_{j,n}$ for the uniform
matroid of rank $j$ on $n$ labels. We identify matroids with their
rank functions. A \emph{quotient} of $M$ is a matroid $p$ on $E$
such that $r-p$ is nondecreasing. Thus every increment of $p$ is
bounded by the corresponding increment of $r$. The \emph{weak order}
$p\le q$ compares only values, requiring $p(Y)\le q(Y)$ for all $Y\subseteq E$.
Restricting or contracting the same labels preserves the quotient
relation and cannot increase the total loss $(r-p)(E)$.

\subheading{Paths and capacities}
Place each label at a vertex of a rooted tree, allowing several or
none per vertex. A \emph{full tree} for $M$ (a depth-decomposition)
has $R$ edges. The root paths of any $Y\subseteq E$ must together
cover at least $r(Y)$ edges. The minimum height in edges is the
contraction$^*$-depth $\delta(M)$, zero exactly at rank zero.
Labels can be pushed down to leaves. Throughout, heights and loss
budgets are nonnegative integers.

For $X\subseteq E$ put $\bar X=E\sm X$ and define
\[
 M_X=M/\bar X,\qquad r_X(Y)=r(\bar X\cup Y)-r(\bar X),\qquad
 \nu_M(X)=R-r(\bar X).
\]
The \emph{private matroid} $M_X$ has rank function $r_X$ (extended
by loops outside $X$) and total rank or \emph{capacity} $\nu_M(X)$.
Capacities are nondecreasing, superadditive on disjoint sets and
can only decrease in a quotient. For $Z\subseteq X$, $(M_X)_Z=M_Z$
and $\nu_{M_X}(Z)=\nu_M(Z)$.

A nonroot vertex $v$ stands for its entering edge. Write $X_v$ for
the labels in its subtree and $m_v$ for the number of edges there,
\emph{including} the entering edge. A tree with $m$ edges is
\emph{partial} for $M$ if
\begin{equation}\label{eq:capacity}
                    m_v\le \nu_M(X_v)\qquad(v\ne\text{root}).
\end{equation}
Summing at the root gives $m\le R$. Call $R-m$ the loss. At zero
loss these tests are equivalent to fullness \cite[Lemma~2.1]{Oracle}.
Indeed the paths of $\bar X_v$ miss the branch. Conversely the
maximal branches missed by $Y$ have disjoint label sets in $\bar Y$,
hence at most $\nu_M(\bar Y)$ edges in total. Prepending $R-m$
edges above the root completes a partial tree to a full one.
Contracting tree edges preserves partiality.

\step{Minor operations}
In a full tree erase a deleted noncoloop or a contracted loop.
To contract a nonloop $e$, erase it and contract its entering edge.
Any path union losing that edge covered the path of $e$, so the
contraction rank formula gives the bound. Otherwise use
$r_{M/e}(Y)\le r(Y)$. Deleting a coloop amounts to contracting it.
This proves minor monotonicity \cite[Proposition~3.3]{KKLM}
as in \cite[\S2.2]{Oracle}. Depth takes the maximum on direct sums,
by restriction and identification of roots. Conversely distinct root
branches of a full tree separate summands. Their ranks are at most
their edge counts and must add to $R$, while labels at the root
are loops. Here and below rank additivity on a partition implies
additivity on subsets by diminishing returns.

\subheading{A formula and its universal property}
For a quotient $q$ of $r$ and integer $s\ge0$ the Higgs lift
$\min(r,q+s)$ is a matroid rank \cite{Higgs,BS}. The mixed case
of submodularity follows from
\[
 r(A)+q(B)\ \ge\ r(A\cap B)+q(A\cup B),
\]
by comparing gains on adding $A\sm B$. The other axioms are immediate.
The rank drops $(r-q-s)_+$ and $\min(r-q,s)$ are nondecreasing.
For $s\le(r-q)(E)$ prepend $s$ edges to a full tree of $q$ to get
one for the lift. For extremality see \cite[Proposition~2.4]{BS},
citing Kelly and Kennedy.

\roomfor{9}
\begin{theorem}[One tree]\label{thm:greatest}
Every partial tree $T$ of $M$ with $m$ edges and root $o$ has a
greatest quotient $p_T$ admitting it as a full tree. For any
quotient $p$ of $M$ of rank $m$,
\[
 T\text{ is full for }p\quad\Longleftrightarrow\quad p\le p_T
 \quad\Longleftrightarrow\quad p(\bar X_v)\le m-m_v\quad(v\ne o).
\]
Compute $p_T$ from the leaves up by
\begin{equation}\label{eq:postorder}
 p_v(Y)=\min\{r_{X_v}(Y),\,1+\textstyle\sum_{w\text{ child of }v} p_w(Y)\},
 \qquad p_T(Y)=\textstyle\sum_{w\text{ child of }o}p_w(Y).
\end{equation}
\end{theorem}
\begin{proof}
The child sum is a quotient of $r_{X_v}$. Indeed only one child can
gain on adding a label, and for it one has contracted more of the
exterior. Induct using diminishing returns, then take a one-step lift.
Condition~\eqref{eq:capacity} gives total rank $m_v$ at that step.
At the root the same argument gives a quotient of rank $m$.
Each edge contributes at most one, and only if some label of $Y$
lies below it.

Expanding the minima gives
\begin{equation}\label{eq:antichain}
 m-p_T(Y)=
 \max_{\mathcal A}\ \sum_{v\in\mathcal A}
                      \bigl(m_v-r_{X_v}(Y)\bigr)
\end{equation}
over antichains of edges (pairwise incomparable in the tree),
including the empty one. At each edge take
its term or continue separately into its children. If $T$ is full
for $p$, then
\[
 \nu_p(X_v\sm Y)=\nu_p(X_v)-p_{X_v}(Y)
                       \ge m_v-r_{X_v}(Y).
\]
Sum over the antichain and bound by $\nu_p(\bar Y)$ to get $p\le p_T$.
The reverse implication follows from the path bounds. The last
equivalence is the capacity test.
\end{proof}

Thus comparing two such formulas of equal rank takes only one
evaluation per edge of the proposed upper tree.

\step{Relation to the edge extension of Briański, Kráľ and Lamaison}
The rank formula also identifies the tamed sets of
\cite[Section~5, especially Lemmas~8--9 and Theorem~11]{BKL}.
For a full tree $T^+$ give every edge a new
label. Require that the edges form a basis, that the old restriction
is $M$, and that each old label is spanned by its path. There is a
greatest such extension. Its rank on old $Y$ and edge set $F$ is
\begin{equation}\label{eq:edges}
                 |F|+p_{T^+/F}(Y).
\end{equation}
Here $T^+/F$ contracts tree edges only. To see the upper bound,
contract $F$ in any such extension and restrict to old labels. These
still span and satisfy the path inequalities for $T^+/F$, so
Theorem~\ref{thm:greatest} applies. For existence run
\eqref{eq:postorder} on both kinds of labels, replacing the first
entry of the minimum by $r_{X_v}(Y)+|F_v|$, where $F_v$ consists of
the selected edges in the branch. This adds coloops to the local
upper matroid and the same lift proof works. Subtract $|F_v|$
at each step. On a selected edge the allowance $1$ becomes $0$,
leaving just the child sum. This is \eqref{eq:edges}. The old rank
is unchanged, the edges are independent and contracting all of a
label's path leaves that label a loop.

For leaf labels this is precisely the extension in \cite{BKL}.
Combine each unary segment of $t$ edges from the root or a branch
point to the next leaf or branch point $v$. Let $F_v^{\rm seg}$
consist of the selected edges on the \emph{whole segment} and
strictly below $v$. The token rules (1)--(2) of \cite{BKL} assign
$r_{X_v}(Y)-\sum_w r_{X_w}(Y)$ old tokens at $v$, with $w$ ranging
over the next segment endpoints, and one token per selected edge
of the segment. Including tokens retained below, the total is
$r_{X_v}(Y)+|F_v^{\rm seg}|$. The number retained is the smaller
of this total and $t$ plus the numbers retained below, exactly
the recursion with unary paths combined. At the root the old ranks
add. Thus for old independent $Y$ no token escapes precisely at rank $|Y|+|F|$,
and old dependent $Y$ is excluded in both tests. This identifies
the independent sets. In particular the rank in
Theorem~\ref{thm:greatest} for a leaf-labelled tree already arises
by contracting a prepended path in that construction and deleting
the other edge labels. We will use its extremal property across
different trees.

\subheading{Minimum loss}
Define
\begin{equation}\label{eq:loss}
 a_h(M)=\min\{R-p(E):p\text{ a quotient of }M,\ \delta(p)\le h\}.
\end{equation}
Call the minimizers \emph{optimal} and let $\PP_h(M)$ be their
weak-order maximal elements. Every full tree of a quotient is
partial for $M$. Thus $R-a_h(M)$ is the maximum number of edges of
a partial tree of height at most $h$. Every $p\in\PP_h(M)$ equals
$p_T$ for \emph{each} full tree $T$ of $p$ of height at most $h$.
These maxima describe exactly the optimal quotients by downward
closure \emph{among quotients of the same rank}. Each has a single
tree working throughout its lower set. We have
\begin{equation}\label{eq:basic}
          \delta(M)\le h+a_h(M),\qquad
          a_h(M/e)\le a_h(M)\le a_h(M/e)+1.
\end{equation}
The first bound is completion. For the second use corresponding
minors and, in reverse, reinstate $e$ as a loop in a quotient of
$M/e$. The loss is also deletion monotone. On a direct sum losses
add and the entire set of optimal quotients is the product of the
sets on the summands. Indeed restriction bounds the ranks on each
part and attaining their sum forces additivity. This also gives the
product rule for maxima.

\subheading{Height one and the dual}\label{sec:stars}
A full tree of height at most one is a star. Each nonroot leaf has
rank at most one, so equality of rank and edge count forces rank one
per edge and additivity. Move all loops to the root. This
\emph{canonical star} has one nonempty parallel class per edge
and just the root at rank zero. Its rank counts classes met.
Conversely disjoint nonempty classes specify such a rank, with
unused labels as loops.

This rank is a quotient of $M$ precisely when each class $C$ has
flat exterior $\bar C$. Indeed adding a member of $C$ to $\bar C$
must raise rank. Conversely a first hit of $C$ starts from a
subset of that flat and so raises input rank too. This distinction
matters for a partial star. A raw leaf with labels $C$ contributes
$\min\{1,r_C(Y)\}$ in \eqref{eq:postorder}, testing whether $Y$
meets $E\sm\cl_M(\bar C)$. For example if $C$ is a triangle
$a,b,c$ and the exterior is a parallel copy of $a$, the leaf tests
only for $b,c$.

The dual rank formula gives $\nu_M(C)=|C|-r_{M^*}(C)$, so
$\bar C$ is flat exactly when deleting any member of $C$ preserves
its dual rank. Such a set is \emph{cyclic} in $M^*$, a union of
circuits. Shrinking each class to a circuit, and conversely using
disjoint circuits as classes, gives $a_1(M)=R-\pi(M^*)$, where
$\pi$ is the maximum number of disjoint circuits. This is the
\emph{deficit} of $M^*$, its corank minus its packing number.
At equal class counts weak order is inclusion after matching
classes. Singleton tests keep all used labels and pair tests
prevent mergers, so each old class must lie in a distinct new
one. The converse follows by counting hits. Thus $\PP_1(M)$
consists of the labelled maximal optimal families of
\cite[\S2]{Packing}.

\subheading{Projection and rows}
Suppose columns $x_e$ over a field $\kk$ span $V$. Projection modulo
$U\subseteq V$ gives
\begin{equation}\label{eq:projection}
       p_U(Y)=r(Y)-\dim(U\cap\spn\{x_e:e\in Y\}).
\end{equation}
For each branch let $H_v\subseteq V^*$ be the linear forms vanishing
on the exterior columns. Its dimension is $\nu_M(X_v)$. Forms for
disjoint branches have disjoint supports on $E$ and their spaces
sum directly. Choose one form in each $H_v$ in postorder, independent
of those already chosen below it. This is possible by
\eqref{eq:capacity} and gives $m$ independent forms. Taking their
common kernel gives a quotient admitting $T$ by the path bounds.
Consequently $a_h(M)$ is the minimum dimension projected out over
\emph{every} field of representation. For an optimal tree extend
the forms to a basis of $V^*$ and discard the $a_h(M)$ added rows.
With $t$ possibly redundant rows, after row operations one removes
$t-R+a_h(M)$ rows to leave independent rows. Conversely the supported
rows of a forest label the edges obtained by adjoining a common
root. Place each column at its
last support vertex, or at the root for a zero column. Its support
then gives the path bound. This proves the matrix interpretation
in the introduction. For prescribed trees see
\cite[Theorem~20 and Corollary~22]{Matrix} and
\cite[Proposition~6.1 and \S6.2]{Oracle}. The construction uses
polynomially many field operations.
Over $\Q$ it has polynomial bit cost as well. Work in a column basis,
compute each nullspace basis directly from the original coordinates
and select from these lists by rank tests. Cramer's rule and the
determinant bound give polynomial bit lengths for the lists,
all tests and the final basis change.

Projection over the given field need not attain the greatest quotient
for a tree. For instance the three points of a binary projective line
have the uniform rank-one quotient as their unique maximum at
height one. Every binary projection losing one rank kills a column.

\heading{How much of a split to keep}\label{sec:split}

For sets $A,B$ their local connectivity
$\lambda_M(A,B)=r(A)+r(B)-r(A\cup B)$ is nondecreasing in either
argument. Write $\beta_M(A)=\lambda_M(A,\bar A)=r(A)-\nu_M(A)$.
For a bipartition $E=A\od B$ into nonempty parts, put
\[
 b=\lambda_M(A,B),\qquad D_{A,B}=M_A\oplus M_B .
\]
Call $b$ its cost and $D_{A,B}$ its residual matroid. This direct sum
is a quotient of $M$ of loss $b$. In a representation one has
projected out the intersection of the two spans.

\begin{lemma}[Full trees {\cite[Lemma~2.6]{Oracle}}]\label{lem:ordinary}
For $|E|\ge2$ a full tree of height at most $h$ yields a split with
$b\le h$ and full trees for both private matroids of height at most
$h-b$. Conversely such trees give a full tree of height at most $h$.
\end{lemma}
\begin{proof}
Separate the branches and the individual labels at the end of the
longest common initial path of all labels into two nonempty groups.
Such a division exists since no branch is empty. Let $\ell$ be the
length of this path. The two groups have edge counts below the path
at most $\nu_M(A),\nu_M(B)$ by \eqref{eq:capacity}. Their deficits
sum to $\ell-b$. Prepending the respective deficits to the two
forests completes both within height $h-b$. Conversely identify
their roots and prepend $b$ edges. The capacities below this new
path are unchanged.
\end{proof}

This is the split in the $\mathrm c^+$-transformation of
\cite[Definition~2.1]{BHJPplus}. See also
\cite[Lemmas~5.3 and~5.5]{BHJP} for recursive depth and the common
path. The next statement allows the shared rank to be divided
between height and loss. The quantifier on the split will matter
when we enumerate all maxima.

\begin{theorem}[Compatible splits]\label{thm:split}
For $|E|\ge2$,
\begin{equation}\label{eq:split}
       a_h(M)=\min_{A,B,c}
       \bigl\{ b-c+a_{h-c}(M_A)+a_{h-c}(M_B)\bigr\},
       \qquad 0\le c\le\min(b,h).
\end{equation}
Let $p$ be optimal. Take \emph{any} split for which
$c=\lambda_p(A,B)$ satisfies
$c+\max(\delta(p_A),\delta(p_B))\le h$. Then $c\le b$, this choice
minimizes \eqref{eq:split}, and both $p_A,p_B$ are optimal for the
indicated heights. If $p$ is maximal, the two are maximal and
\begin{equation}\label{eq:normalized}
         p=\min\{r,c+(p_A\oplus p_B)\}.
\end{equation}
\end{theorem}
\begin{proof}
For the upper bound combine optimal private quotients as
$q=q_A\oplus q_B$, then restore $c$ ranks towards $r$. The result
has the required loss and a tree with $c$ common edges. Moreover
$r(A)-q(A)\ge b$, and likewise for $B$. Thus the lift agrees with
$c+q$ on supersets of either part, recovering each factor on
contracting its sibling.

For the converse a split as in the statement exists by
Lemma~\ref{lem:ordinary} for $p$. Let $u,v$ be the private losses.
Direct subtraction gives
\[
 u=c-b+(r-p)(A),\qquad v=c-b+(r-p)(B),\qquad
 a_h(M)=b-c+u+v .
\]
If $s=c-b>0$, both children have lost at least $s$. Restore $s$ ranks
to each at a height cost of at most $s$, then use $b$ common edges
at the parent. The resulting height is at most $h$ and the loss
drops by $s$, a contradiction. Hence $c\le b$. The upper bound now
forces equality and private optimality.

The residual of $p$ is a quotient of $p$ of loss $c$, so the
right side of \eqref{eq:normalized} dominates $p$ and is optimal.
Maximality gives equality. Increasing a child pointwise at the same
optimum can only increase the parent. Any strict increase survives
on contracting the sibling, as shown above.
\end{proof}

The height condition cannot be dropped. On a four-element circuit,
two disjoint parallel pairs give an optimum of rank two at height
one. A split crossing both pairs has $c=2>b=1$.

\subheading{A normalized description}
Fix $p\in\PP_h(M)$ of loss $a>0$. Recursively apply
Theorem~\ref{thm:split}. At a node $X$ the data are $M_X,p_X$,
a height budget $h_X$ and loss $a_X$. In particular
\begin{equation}\label{eq:outside}
       \nu_M(X)-\nu_p(X)=a_X,\qquad
       (r-p)(\bar X)=a-a_X .
\end{equation}
Stop at zero loss with any full tree within budget, or at height
zero with no edges. Also stop if $r_X(X)=h_X+a_X$, using a path
of length $h_X$ with all labels at the end. Truncation to $h_X$ is then optimal and dominates
every rank of that size. Otherwise separate a direct sum in one
step into its positive-loss components and, if present, a single
group of all zero-loss components. At a connected node use a split
from the theorem, with $b\ge1$. Call these the positive-cost splits.
This produces a partial tree of the required size and height by
identifying roots and prepending the indicated $c$ edges at each
such split. Its greatest quotient is $p$.

Over all positive-cost splits we have
\begin{equation}\label{eq:charging}
          \sum(b-c)\le a,\qquad \sum c\le ah,\qquad
          \sum b\le a(h+1).
\end{equation}
Indeed start with $a$ units, pass to each child its loss and
discard $b-c$ units at a split. Charge $c$ to any one unit present
before the discard. Each unit travels down one path and is charged
at most $h$. Along any single path $\sum b\le h+a$. The total
number of nodes is $O(a(h+1))$. Each direct sum is at the root or
below a positive-cost split, with at most one zero-loss child. The
tree of positive-loss nodes has at most $a$ leaves, so its branching
nodes have at most $2a-2$ children in total.

\subheading{Cyclic sets}
A set is cyclic if each of its elements is in the closure of the
others. This property passes to quotients by comparison of increments.
We extend the circuit bound \cite[Proposition~3.4]{KKLM} to cyclic
sets, following the proof of the exact circuit depth in
\cite[Lemma~2.2]{Oracle}.
\begin{lemma}\label{lem:cyclic}
In depth at most $h$ a cyclic set of nullity $s$ has at most $s2^h$
labels. A circuit on $t$ labels has depth $\lceil\log_2 t\rceil$.
Consequently $a_h(M)\le k$ forces every circuit of $M$ to have size
at most $(k+1)2^h$.
\end{lemma}
\begin{proof}
Restrict to the cyclic set. In positive rank put all labels at leaves
of a full tree and set $z_v=|X_v|-m_v$. Every $z_v\ge1$, since deleting
one member costs no rank, so deleting $X_v$ costs at most $|X_v|-1$.
The $z_v$ sum to $s$ at the children of the root. At each other
internal vertex their child sum is $z_v+1\le2z_v$, and a leaf carries
$z_v+1\le2z_v$ labels. This proves the bound, including the trivial
rank-zero case separately. For $t=2^j$, $j\ge1$, one initial edge
followed by a complete binary tree of height $j-1$ with two labels
per leaf is full for the circuit by \eqref{eq:capacity}. Contract
to obtain shorter circuits, including a singleton loop. Finally a
circuit of $M$ has nullity at most $k+1$ in a quotient of loss at
most $k$.
\end{proof}

\heading{Positive tests on few labels}\label{sec:cert}

To recognize a lower set it suffices to measure losses on
independent sets. Coordinating the bases bounds their union.

\begin{theorem}[Sparse tests]\label{thm:tests}
Fix $p\in\PP_h(M)$ with $a=a_h(M)>0$. Among quotients $p'$ of loss
at most $a$, the condition $p'\le p$ is a conjunction of
$O(a(h+1))$ tests
\begin{equation}\label{eq:positivetest}
                  (r-p')(Y)\ge j,\qquad |Y|=r(Y)\le j2^h,\quad
                  1\le j\le a.
\end{equation}
Their union has size at most $2a2^h$. Alternatively use only
dependence tests on independent sets of size at most $2^h$, at most
$2^{O(a(h+1))}$ tests within that union. In each column basis
at most $a2^h$ columns together span a space containing \emph{all}
kernels $U$ with $\dim U=a$ and $p_U\le p$.
\end{theorem}
\begin{proof}
Start with the test for loss $a$ on $E$. At every other node $X$ of
the normalized description require loss at least $a-a_X$ on $\bar X$,
ignoring trivial tests. Necessity follows from \eqref{eq:outside}.
Conversely we have equality of total ranks and
$\nu_{p'}(X)\ge\nu_p(X)$ at every such node. These are sufficient for
all the common paths, including a terminal path. At a zero-loss
terminal, the exterior has full loss, so after contracting it
$p'$ and $M$ agree. Hence all the edges there work as well.
Theorem~\ref{thm:greatest} proves sufficiency.

For a test of loss $j$ choose a basis $I$ in $M$ of the tested
set. It spans the set also in $p$, so $p\res I$ has nullity $j$.
Keep just its noncoloops. These form a cyclic set of nullity $j$,
of size at most $j2^h$ by Lemma~\ref{lem:cyclic}. The shorter test
holds for $p$, hence for all $p'\le p$, and implies the old one by
monotonicity of loss. Taking the prescribed basis for the first
test and using \eqref{eq:projection} proves the support assertion.

\step{Coordinating the choices}
Begin with a basis $D$ of $M$. At each positive-cost split extend
the two parts of the current basis separately to bases of the two
sides before contraction. This adds $b$ labels in total. For the
private children choose bases inside the respective parts of the
current basis, which span after contracting the sibling. At a direct
sum just take the relevant basis parts. Let $J$ be $D$ together with
all added labels. Each exterior has a basis in $J$, obtained by
successively appending bases of the siblings along its path. Each
shortened test therefore lies in the noncoloops of $p\res J$.

At $X$ let $J_0$ be the labels there from $D$ and from additions
strictly above $X$. Since $J_0$ contains a private basis,
$z=|J_0|-p_X(J_0)\ge a_X$. We claim that $p_X\res(J\cap X)$ has at most
\begin{equation}\label{eq:cycliccharge}
                          (z+a_X)2^{h_X}
\end{equation}
noncoloops. This holds by the cyclic bound whenever there are no
further additions. At a split the child values of $z$ sum to at
most $z+b+c$. Indeed the $b$ additions increase nullity by at most
$b$, and passing to the direct sum of the private quotients loses
at most $c$ more ranks. That sum is a quotient of $p_X$, so all
noncoloops remain noncoloops, each in its own part. The child losses
sum to $a_X-b+c$. Thus the inductive bounds sum to at most
\[
            (z+a_X+2c)2^{h_X-c}\le (z+a_X)2^{h_X}
\]
since $z+a_X\ge2$ at such a split and $c\le 2^c-1$. A direct sum
just adds the bounds. At the root $z=a$. The argument also applies
if we stop the choices early at any nodes.

\step{Dependence only}
For each shortened $Y$ require every circuit of $p\res Y$ to be
dependent in $p'$. This implies $p'(Y)\le p(Y)$, and is necessary
for $p'\le p$. Find one circuit greedily and recurse on deleting
each of its elements in turn. Every other circuit omits some such
element. The nullity falls by one at each step from at most $a$,
and the branching is at most $2^h$ by Lemma~\ref{lem:cyclic}.
\end{proof}

\heading{One rank and all progressive extensions}\label{sec:directions}

An extension $G$ of $M$ by a nonloop $z$ is \emph{progressive} if
$\delta(G/z)<d=\delta(M)$. A coloop cannot work. For a spanned
nonloop, $p=G/z$ is a quotient of loss one. Conversely any such
quotient specifies a unique extension by
\[
                  r_G(Y\cup\{z\})=1+p(Y)\qquad(Y\subseteq E).
\]
Indeed $0\le r-p\le1$, and the diminishing returns across the two
layers of the rank table are exactly the increment comparison and
monotonicity of $r-p$. At $d=0$ progress is impossible. For $d>0$
a progressive extension exists precisely when $a_{d-1}=1$, and
it lowers depth by one. This happens exactly when a unique
component has depth $d$. Each such component requires positive
loss. Conversely its full tree
has a common first edge by connectedness. Contracting this edge
gives the required partial tree.

The order of progressive extensions by pointwise rank is that of
their quotients. It is reversed inclusion of the families of old
sets spanning $z$. Progress is downward closed among nonloop
extensions. The pointwise maximum of two extension ranks is again
an extension rank, by intersection of modular cuts \cite{Crapo}.
For completeness, the new spanning predicate is the conjunction
of the two old ones, hence upward closed. The maximum is
nondecreasing, and the only possible failure of submodularity
would be for two sets containing $z$ whose old parts both span $z$
but whose intersection does not, with equality in submodularity on
the old parts. Equality forces that intersection to span $z$ in
each extension. This proves the assertion.

Suppose a conjunction of positive closure tests implies progress
and holds at a maximal progressive $G$. Every nonloop extension passing it
still passes after taking the maximum with $G$, so it lies below
$G$. Conversely all nonloop extensions below $G$ pass. Thus
\emph{one conjunction per maximum is optimal} for a disjunction
on arbitrary nonloop extensions. A loop passes all positive tests.
To accept only a loop use the single test on the empty set.

\subheading{A rank profile intrinsic to the extension}
Call a partial tree with $R-1$ edges short. Write $G_T$ for the
extension with $G_T/z=p_T$. Among the branches tight
in \eqref{eq:capacity} take the distinct maximal label sets
$X_1,\ldots,X_s$. They are disjoint. Define the \emph{profile}
$q_T=\bigoplus_i M_{X_i}$, with loops on the remaining labels,
and its \emph{gap} $g_T=R-q_T(E)$.

\begin{theorem}[Canonical description]\label{thm:profiles}
The maximal progressive extensions are the maximal $G_T$ from
short trees of height at most $d-1$. For every short tree,
writing $q=q_T$ and $g=g_T$,
\begin{equation}\label{eq:profile}
       p_T=\min\{r,q+g-1\},\qquad
       z\in\cl_{G_T}(Y)\ \Longleftrightarrow\ (r-q)(Y)=g.
\end{equation}
The extension determines the profile. Its order is given by
containment of component sets as in \eqref{eq:blocks}. In a
representation the nonzero vectors giving extensions below $G_T$
are precisely the nonzero members of a space of dimension $g$.
Extension order among the $G_T$ agrees with inclusion of these
spaces. Thus all progressive directions are given by the list of
spaces for the maxima, with zero removed.
\end{theorem}
\begin{proof}
The first assertion follows from Theorem~\ref{thm:greatest}.
The rank $q$ is a quotient by disjointness and diminishing
returns, and $q(E)$ counts the edges in the indicated branches.
Thus $g\ge1$. A quotient of loss one admits $T$ precisely when it
has full loss on each $\bar X_i$. Indeed only tight branches
can fail their tests. Now $r-q$ attains $g$ there since the
corresponding private ranks agree. The displayed lift thus works.
Every quotient admitting $T$ agrees with $M$ after contracting each
$\bar X_i$, so dominates $q$ in increments. Its rank is bounded by
$q+g-1$ and by $r$, proving \eqref{eq:profile}.

This gives the spanning rule as well. If $G_L\le G_T$, this equality
for $L$ holds on each tight exterior for $T$. Hence $q_L$ agrees
thereafter with $M$ on the corresponding private matroid, and
$q_L-q_T$ is nondecreasing by the same disjointness argument.
Equality of extensions forces equality of profiles. A strict
comparison forces $g_L<g_T$, since equal gaps force equality of
profiles and extensions. In particular the gap is strictly increasing along chains.

When the tight sets are the two sides of a bipartition, this is
the extension of Geelen, Gerards and Whittle
\cite[Theorem~6.1, Lemma~6.3 and Claim~6.3.1]{GGW}. In that case
$q(Y)+g=r(A\cup Y)+r(B\cup Y)-R$, so spanning means modularity of
$A\cup Y,B\cup Y$. Related relatively free extensions in a common
span and lifting over contraction appear in
\cite[Theorem~5.24 and Lemma~6.2]{BHJP}.

\step{A containment description}
Write $\mathcal C(W)$ for the positive-rank components of $M_W$
as label sets, and $\mathcal B_T=\bigcup_i\mathcal C(X_i)$ for
those of $q_T$. Write $\mathcal A\preceq\mathcal B$ if every member
of the first family is contained in some member of the second. Then
\begin{equation}\label{eq:blocks}
 z\in\cl_{G_T}(\bar W)\ \Longleftrightarrow\
 \mathcal C(W)\preceq\mathcal B_T,\qquad
 G_L\le G_T\ \Longleftrightarrow\ \mathcal B_T\preceq\mathcal B_L .
\end{equation}
Indeed spanning means that the private ranks of $q_T$ and $M$ on
$W$ coincide. Contraction respects direct sums, giving necessity.
Conversely each covered component has its capacity unchanged in the
profile, by further contraction inside its tight branch. These
capacities sum to $\nu_M(W)$ and are bounded in sum by $\nu_{q_T}(W)$.
This proves equality, and testing at the tight exteriors gives the
second rule.

\step{Over a field}
Write $\spn Y$ for the span of the indicated columns. The space
\begin{equation}\label{eq:space}
             L_T=\bigcap_i\spn\bar X_i\subseteq V
\end{equation}
contains precisely zero and the vectors whose extensions are below
$G_T$, taking the empty intersection to be $V$. In fact the map
$V\longrightarrow\bigoplus_i V/\spn\bar X_i$ is onto, since the
columns in $X_i$ generate just the $i$th factor. The image of
$\spn Y$ has dimension $q(Y)$. Hence
\[
      \dim L_T=g,\qquad \dim(L_T\cap\spn Y)=r(Y)-q(Y).
\]
In particular $Y$ spans $z$ in $G_T$ exactly when $L_T\subseteq\spn Y$.
Testing the tight exteriors shows that $G_{T'}\le G_T$ implies
$L_{T'}\subseteq L_T$. The spanning rule gives the converse, over
any field. This proves the theorem.
\end{proof}

Over an infinite field the spaces for the maxima are precisely the
maximal positive-dimensional linear subspaces in the set of
progressive vectors \emph{together with zero}. Indeed a finite
union of proper subspaces cannot cover a vector space, by
multiplying nonzero annihilating linear forms. Avoiding the
proper intersections with column spans
also realizes $G_T$ itself. The binary triangle illustrates the
finite-field exception. Its unique maximum as an extension is
$U_{2,4}$, which has no binary representation.

\begin{remark}[Rational directions]\label{rem:rational}
Gajarský, Pekárková and Pilipczuk \cite[Theorem~6]{GPP} bound
progressive vectors over finite fields. The rational count in
\cite[v1, Theorem~43]{GPP}, read with unrestricted candidate
vectors, fails even projectively. The fixed columns
$(1,0),(0,1),(1,1)$ over $\Q$ have depth two and every rational
line in their span reduces the depth to one. Thus the directions
$(1,t)$, $t\in\Q$, are distinct at fixed input entry size.
\end{remark}

\subheading{The number of tests}
\begin{theorem}\label{thm:one}
For a maximal progressive extension, $1\le g\le d$. Its lower set
among nonloop extensions is specified by at most
\begin{equation}\label{eq:tau}
 \tau(d,g)=
 \begin{cases}
     g+1&\text{if }g<d,\\
     \max(1,d-2)&\text{if }g=d
 \end{cases}
\end{equation}
tests $z\in\cl(Y)$ on independent sets of size at most $2^{d-1}$,
using in total at most $2^d$ labels. The bound on the number is
sharp for each pair $(d,g)$.
\end{theorem}
\begin{proof}
Follow the single unit of loss in the normalized description at
height $d-1$. At a direct sum follow the unique deepest component,
keeping the gap. At a positive-cost split either $c=b-1$ and both
children have loss zero, or $c=b$ and just one child, say $A$, has
loss one. In the former case both sides span $z$ by
\eqref{eq:outside}. In the latter just $A$ spans it, and $G/B$ is
a maximal progressive extension on $M_A$ at original depth $t=d-b$.
Indeed that depth is at most $t$ by completion and exceeds $t-1$
by positive loss. The other side has private depth at most $t-1$. Thus in both
cases $b+\max(\delta(M_A),\delta(M_B))=d$ by
Lemma~\ref{lem:ordinary}. Every split of the indicated kind was
also optimal before projecting.

In the first case the profile is $M_A\oplus M_B$ and $g=b$.
In the second it is $q_A\oplus M_B$ and $g=g_A+b$, where $q_A$ is
the child's profile. To see both statements use the tree assembled
at this split. The common path has slack, child capacities are
unchanged and in every full child tree all root branches are tight
and separate summands, with only loops at the root. This proves
the direct sum assertion as well. At a path terminal $R=d$ the
profile is zero and $g=d$, including depth one. These rules give
$g\le d$ by induction.

\step{Saving tests at full gap}
Suppose $g=d$. If the loops of $q$ contain an $M$-independent
$d$-set $I$, one test on $I$ suffices. It spans $z$ by
\eqref{eq:profile}, and every set $Y$ spanning $z$ in $G$ satisfies
\[
                 r(Y\cup I)\le q(Y\cup I)+d=q(Y)+d=r(Y).
\]
Thus a nonloop in the closure of $I$ must be in the closure of
every such $Y$. This applies at $R=d$. We claim it also applies
whenever $d\le3$ and $g=d$.

Pass to the deepest component, so assume connectedness. If both
sides span $z$, then $b=d$, the private children have rank zero
and $R=d$. If just $A$ spans $z$ and $d\le2$, we must have $t=1$.
A depth-one matroid admitting progress has rank one, and the other
child has rank zero. Thus a connected full-gap matroid of depth
at most two always has rank equal to its depth.

For $d=3$ in the remaining case, let $C$ be the unique component
of depth $t\le2$ in $D_{A,B}$. It lies in $A$ and has inherited gap
$t$. Hence $\nu_M(C)=t$ and $q(C)=0$. Write $F=E\sm C$ and
$\ell=\beta_M(C)$. The private matroid on $C$ is the indicated
component. On $F$ the restriction of $D_{A,B}$ is a quotient of
$M/C$ of loss $b-\ell$, by contracting $C$ on both sides. Its
depth is at most $t-1$. Completion gives
$\delta(M/C)\le t-1+b-\ell$. If $\ell<b$, splitting at $C$ gives
\[
                 d\le \ell+\max(t,t-1+b-\ell)\le d-1 .
\]
So $\ell=b$ and $r(C)=t+b=d$. A basis of $C$ works.

\step{Recursing and shortening}
Use the single test just proved at $R=d$ or at full gap with
$d\le3$. At a direct sum keep the deepest component's tests,
without padding. They force the new nonloop to be spanned there,
so it extends just that summand by rank additivity. At a split
where both sides span $z$, test $A,B$. Otherwise test $A$ and
$B\cup Y$ for each child test $Y$ on $A$. All these tests hold
in $G$. To verify sufficiency, if both sides span the new nonloop
the projected connectivity is $b-1$ and the private ranks are
unchanged. In this case the two ordinary private depths are at most
$d-b$, also in the continuing case. If only $A$ spans it, the
projected connectivity is $b$ and the child tests apply after
contracting $B$. The other private matroid is unchanged. In both
cases Lemma~\ref{lem:ordinary} gives progress. The pointwise maximum
argument identifies the lower set. The two-test stop has $g=b<d$,
and a continuation adds one test to a bound of
$\tau(d-b,g-b)$. This fits \eqref{eq:tau} since a full-gap
continuation has $d\ge4$.

Use the coordinated basis choices of Theorem~\ref{thm:tests} down
this one path, stopping where the tests stop. If $I$ is prescribed
at the end, choose the initial basis to contain it and retain it
in every private basis along the path. This is possible because it
is independent even after all those contractions. The chosen side
bases give a basis of each test inside $J$. For $B\cup Y$ append
a private basis of $Y$ to a basis of $B$. Omitting summands
at a direct sum requires no extra labels. Keep just the unique
circuit on that basis in $G/z$, which has nullity one there.
These tests still hold in $G$ and imply the original ones. The
bound \eqref{eq:cycliccharge} and Lemma~\ref{lem:cyclic} give the
two size bounds. Sharpness follows in Section~\ref{sec:examples}.
\end{proof}

\heading{Families of optimal kernels}\label{sec:geometry}

Keep a representation with span $V$ over $\kk$. Write $a=a_h(M)$.
The Grassmannian $\Gr(a,V)$ parametrizes the $a$-dimensional
subspaces. We use its usual matrix charts, in which a chosen
nonsingular minor of a basis matrix is made the identity. Closed
conditions are polynomial equations in these charts. Over finite
fields, geometric assertions refer to scalar extension to the
algebraic closure.

\begin{theorem}\label{thm:geometry}
For $p\in\PP_h(M)$ put
\[
               \GG_p=\{U\in\Gr(a,V): p_U\le p\}.
\]
These closed families have points over the ground field, and their
union is exactly the set of optimal kernels. They are its distinct
geometrically irreducible components. Over every infinite field
$p_U=p$ on a nonempty dense open subset of $\GG_p$. For \emph{any}
tree $T$ of height at most $h$ full for $p$, the component has
dimension
\begin{equation}\label{eq:dim}
 D_p=\sum_v\bigl(\nu_M(X_v)-\nu_p(X_v)\bigr)
     =\sum_v\min_{w\text{ on the path to }v}
                          \bigl(\nu_M(X_w)-m_w\bigr)\ \le ah .
\end{equation}
All sums and minima here use edges. The dimension is independent
of the representation. It can equal $ah$ over every field.
\end{theorem}
\begin{proof}
Write $W=U^\perp$ and recall the spaces $H_v\subseteq V^*$ of
forms supported on $X_v$. By Theorem~\ref{thm:greatest} the
conditions are
\begin{equation}\label{eq:incidences}
                \dim(W\cap H_v)=\nu_{p_U}(X_v)\ge m_v.
\end{equation}
They are closed by vanishing of minors. Every such $W$ is spanned
by an independent tuple of rows, one in each $H_v$, by the postorder
choice of Section~\ref{sec:trees} inside $W$. Conversely every such
tuple gives a point. This proves nonemptiness, and the union assertion
follows from the maximality description of optimal quotients.

Over an infinite field the tuples form a nonempty open subset of the
affine space $\prod_v H_v$. It is irreducible since a product of
nonzero polynomials cannot vanish everywhere. The span map is regular
in the indicated charts by elimination, so the image is irreducible.
For any $Y$, the restriction of $H_v$ to $Y$ has dimension
$r_{X_v}(Y)$. Restricted child row spans add directly. Choose the row
at $v$ to increase this dimension of the child span whenever still
below $r_{X_v}(Y)$, simultaneously for all $Y$. One avoids just
finitely many proper subspaces. This realizes \eqref{eq:postorder},
including independence by taking $Y=E$. The nonvanishing of suitable
minors makes realization of $p$ an open condition. Thus containment
of families implies weak order of the greatest ranks. Distinct
maxima give incomparable families, proving the component assertion
also after scalar extension.

Over that open set the tuples mapping to a fixed $W$ form a nonempty
open subset of $\prod_v(W\cap H_v)$, of dimension
$\sum_v\nu_p(X_v)$. Locally this is an open subset of a product over
the base. Indeed use fixed nonzero minors to choose bases of all
intersections by elimination and express the rows in those bases.
Subtracting from $\sum_v\dim H_v$ proves the first equality
in \eqref{eq:dim}. For the second apply \eqref{eq:antichain} to
$Y=\bar X_v$. An incomparable edge contributes at most zero.
Strict descendants together contribute at most $m_v-1$, whereas
$v$ contributes $m_v$. An ancestor $w$ including $v$ contributes
$\nu_M(X_v)-(\nu_M(X_w)-m_w)$ and precludes all other positive
terms. This proves the path formula.

\step{The height bound and a chart over the ground field}
Now use a normalized tree. At a positive-cost split with child
losses $i,j$ the $c$ prefix edges each contribute the current
loss $a=b-c+i+j$ by \eqref{eq:outside}. The remaining terms are
the child dimensions. Direct sums add dimensions, zero-loss or
zero-height stops contribute zero, and a path stop contributes $ah$.
Telescoping gives
\begin{equation}\label{eq:dimdeficit}
             ah-D_p=\sum_{\text{positive-cost splits at }X}
                                (b-c)(h_X-c).
\end{equation}

For later counting, there is an open chart with all $D_p$ coordinates
free over $\kk$. At a split the forms supported on the two sides
give spaces $H_A,H_B$ in direct sum of total codimension $b$.
Choose the two child spaces $W_A,W_B$ there. The supported-row
description allows any $c$ additional dimensions modulo
$L=W_A\oplus W_B$. Require a fixed set of $c$ pivot coordinates
in the quotient by $H_A\oplus H_B$, possible as $c\le b$. Now
$W\cap(H_A\oplus H_B)=L$, so the children can be recovered by
intersection. The remaining $b-c$ coordinates and the $i+j$
coordinates along $(H_A\oplus H_B)/L$ are free for each added row.
Use child nonpivot coordinates as complements. These are reversible
eliminations on open charts and give $ca$ more parameters. Use
products at direct sums and ordinary Grassmannian charts at path
stops.

Finally take all nonzero zero-one columns of length $h+a$. Any
two sets of positive capacity meet. Indeed choose nonzero forms
vanishing on their respective exteriors. If no unit vector is seen
by both, the sum of two units, one seen by each, is seen by both.
Thus partial trees must be paths. The optimum has loss $a$ and the
whole Grassmannian is one family.
\end{proof}

For ordinary one-step truncation, Jurrius and Pellikaan
\cite[proof of Theorem~8]{JP} avoid a union of hyperplanes over
$\F_{q^m}$ using $q^m>\binom{n}{R-1}$. Here depth limits the test
size and homogeneity in each row allows equality in the bound below.

\begin{corollary}[Realizing a maximum over a finite field]\label{cor:largefield}
Let the given representation be over $\F_q$, let $n=|E|$ and set
$t=\min(R-a,2^h)$. If $q\ge\binom nt$, every $p\in\PP_h(M)$ is
attained by a projection of that representation. The same criterion
applies after extending the field. For $t=1$ the bound is sharp.
\end{corollary}
\begin{proof}
If $a=R$, project to zero. Give the row tuple in $\prod_v H_v$
coordinates over $\F_q$. Extend each independent $t$-set of $p$
to one basis of $p$ and take the determinant on those columns.
Generic realization over the algebraic closure makes the product
a nonzero polynomial, homogeneous of degree at most $\binom nt\le q$
in each row.

Serre's bound for homogeneous forms \cite[p.~351]{Serre}, applied
row by row, gives a nonzero value over $\F_q$. To see this directly,
replace $z^q$ by $z$ in each variable as in the proof of
\cite[Theorem~1.1]{Alon}. In a row of degree $q$ only pure powers
change, becoming distinct linear terms. All others retain row degree
$q$, so no terms coalesce. The resulting nonzero polynomial has
degree below $q$ in each variable. Now interpolate successively
\cite[Lemma~2.1]{Alon}.

At such a point the rows are independent. Their column matroid $p'$ satisfies
$p'\le p$ and $\delta(p')\le h$. A strict inequality would make some
$p$-independent set a circuit of $p'$, of size at most $t$ by
Lemma~\ref{lem:cyclic}. Extend it to a $p$-independent $t$-set,
a contradiction.

For sharpness take all $q+1$ points of the projective line at
$h=1$. The unique maximum makes all labels parallel nonloops,
whereas every projection of loss one kills a column.
\end{proof}

\step{Where these varieties sit}
Extend bases upwards, keeping each child's list consecutive, and
complete at the root. Each $H_v$ now occupies a coordinate interval
$I_v$ in $V^*$. The tree, capacities and $R$ suffice to fix the
intervals, hence the linear equivalence class of each component
over a fixed field. In dual coordinates a basis matrix of $U$
has column rank at most $|I_v|-m_v$ on $I_v$ by \eqref{eq:incidences}.
Over an algebraic closure irreducibility gives simultaneous maximum
ranks on \emph{all} intervals. Imposing these maxima as upper bounds
defines the same set, since the original intervals are included.
Thus each component in these coordinates is an interval positroid
variety with its reduced structure \cite[\S1.1 and Proposition~2.1]{Knutson}.
Consequently over $\C$ each component is normal and Cohen--Macaulay
and has rational singularities \cite[Theorem~5.13]{KLS}.
The adapted basis can vary with the tree. The rank $p$ concerns the
original labelled columns. Compare the basis shape loci in \cite[\S5]{Marcott}
and the moduli of codimension-one subspaces of a fixed realization in
\cite[Proposition~3 and Theorem~8]{JMRS}.

\begin{example}
The zero-one example of Theorem~\ref{thm:geometry} at $h=2,a=1$
over $\F_2$ has seven columns and the unique maximum $U_{2,7}$.
It is not even abstractly binary, since a binary plane has only three
nonzero vectors. Nevertheless every binary line in the original
span gives an optimum.
\end{example}

\step{Counting by strata}
The bounds on $\GG_p$ select whole strata of fixed cyclic interval
ranks, each isomorphic to an open Richardson variety
\cite[Theorems~5.9--5.10]{KLS}. For arbitrary characteristic see
\cite[Proposition~3.6]{KLSproj}. This works on $\F_q$-points since
field extension preserves ranks and the inverse takes sums and
intersections with a coordinate flag \cite[Lemmas~5.7--5.8]{KLS}.

In Deodhar's formula \cite[Theorem~1.3]{Deodhar} a stratum of
dimension $e$ contributes terms $q^i(q-1)^j$ with $2i+j=e$.
Exactly one has $i=0$. See \cite[Lemma~3.5, Theorem~4.2, Remark~4.3
and Proposition~5.2]{MR} for the parametrization over arbitrary
fields and \cite[\S\S1.7 and~2.1]{GL} for the positroid setting.
This gives a polynomial with nonnegative coefficients in $q-1$,
monic of degree $D_p$ since only the dense stratum has that dimension.
Our direct proof gives a polynomial-time tree recursion and derives
\eqref{eq:count} from the chart and a count of the fibres.

\begin{proposition}[Counting one component]\label{prop:pointcount}
Over a field of order $q$, the size of $\GG_p(\F_q)$ is a monic
integer polynomial in $q$ of degree $D_p$ determined by the tree
and capacities. It is computable in polynomial time and has
nonnegative coefficients in powers of $q-1$. Moreover
\begin{equation}\label{eq:count}
       q^{D_p}\le |\GG_p(\F_q)|\le (1-1/q)^{-D_p}q^{D_p}.
\end{equation}
\end{proposition}
\begin{proof}
The chart in Theorem~\ref{thm:geometry} gives the lower bound. Count the ordered
supported tuples by postorder and again in their fibres, obtaining
\[
 \prod_v(q^{\nu_M(X_v)}-q^{m_v-1})=
 \sum_{U\in\GG_p(\F_q)}
              \prod_v(q^{\nu_{p_U}(X_v)}-q^{m_v-1}).
\]
One avoids exactly the span of the $m_v-1$ descendants. Each summand
is at least the product with $p$ in place of $p_U$. On division,
equal factors cancel. At most $D_p$ remaining factors cost at most
$(1-1/q)^{-1}$ apiece beyond the leading power of $q$.

For the polynomial count, decompose $V^*$ recursively as the
direct sum of the child spaces and a complement, grouping two
summands at a time. At each node count $j$-spaces satisfying the
conditions in that subtree. Discard dimensions violating the node's
own condition, with no conditions on inserted nodes. A leaf of
dimension $u$ starts with the Gaussian coefficient $\qbin{u}{j}$,
where
\[
 \qbin{u}{j}=\qbin{u-1}{j}+q^{u-j}\qbin{u-1}{j-1}.
\]
Indeed sort by intersection with a fixed hyperplane, using one
choice for the zero space and zero for impossible dimensions.
At a sum of dimensions $u,v$, fix child intersections of dimensions
$s,t$. Modulo their sum the remaining space is the graph of an
isomorphism between two subspaces of the respective quotients,
since both projections are injective. With $\ell=j-s-t$ multiply
the two child counts by
\[
           \qbin{u-s}{\ell}\qbin{v-t}{\ell}
                   \prod_{i=0}^{\ell-1}(q^\ell-q^i)
\]
and sum over feasible $s,t$. Use $j=R-a$ at the root.
All operations preserve nonnegativity in $q-1$, including the
factors $q^i(q^{\ell-i}-1)$. The degrees and number of operations
are polynomial. Evaluation at $q=2$ bounds each coefficient by
$2^{O(R^2)}$ since the same nested spaces of the prescribed
dimensions exist over $\F_2$, and a subspace needs at most a square
matrix of coordinates. Finally apply \eqref{eq:count} over arbitrarily
large finite extensions of the given field to obtain the leading
term.
\end{proof}

\subheading{The union can depend on the realization}
The incidence conditions control one component. Their overlaps
in the original coordinates contain more information. For related
dependence on the realization of $U_{3,6}$ in tropical geometry see
Lamboglia \cite[Examples~3.3--3.4]{Lamboglia} and
\cite[Example~25]{JMRS}.

\begin{proposition}\label{prop:overlap}
Over each finite field of order $q>595$ there are two representations
of $U_{5,8}$ with different numbers of progressive vectors. In both
cases there are $35$ canonical vector spaces of dimension three.
\end{proposition}
\begin{proof}
Here $\nu_M(X)=\max(0,|X|-3)$. A fork in a partial tree forces
complementary four-sets, each with just one edge, and all other
edges on their common prefix. Such a tree with $m$ edges has height
$m-1$. Thus $d=4$, and a short tree of height three requires a
fork. For a division into four-sets $A,\bar A$, the fork works
precisely for the nonzero vectors in the three-dimensional space
\[
                   L_A=\spn A\cap\spn\bar A.
\]
For each of the $35$ unordered divisions the profile has the two
four-sets as components, each of rank one. Thus all give distinct
maxima by \eqref{eq:blocks}.

Take distinct field elements $t_i$ and let $N$ have columns
$w_i=(1,t_i,t_i^2)^{\mathsf T}$. Use a row basis of $\ker N$ as
the representing matrix, valid by Vandermonde determinants and
duality. Identifying $V^*$ with $\ker N$, the space $L_A^\perp$
is spanned by the two relations on $A,\bar A$, each unique up to
scale with full support on its four labels.

For distinct divisions use one as rows and the other as columns of
a two-by-two array of labels. All four cells are nonempty.
A vector common to $L_A^\perp,L_B^\perp$ is a relation on every
row and every column. One coefficient determines the others, so
the intersection has dimension at most one and any nonzero vector
in it has full support. Its weighted sums of the $w_i$ in the cells
agree up to alternating signs and are nonzero since a cell has at
most three labels. Two singleton cells are impossible as distinct
$w_i$ span different lines. Thus the four cells must be pairs, with
their secants concurrent in the projective plane. Conversely express
a common point with alternating signs on the four pairs to obtain
such a relation. Hence $\dim(L_A\cap L_B)$ is two in the concurrent
case and one otherwise.

First avoid all such concurrences. Fix seven parameters. There are
$7\cdot15$ choices of partner for the eighth label and pairing of
the other six. Two fixed secants meet off the conic. The line from
their intersection to the chosen partner excludes at most one
further parameter. We can therefore avoid all these coincidences.
The union has at least $35q^3-\binom{35}{2}q$ points.

Next choose four disjoint pairs with common sum $s$, taking $s=0$
in odd characteristic and $s\ne0$ in characteristic two. The
involution $t\mapsto s-t$ supplies the pairs. Their secants all
contain $(0:1:s)$ by subtraction. Using these pairs as cells gives
a union of size at most $35q^3-q^2$ by subtracting just this overlap.
The bounds are strictly separated for $q>595$, also after removing
zero.
\end{proof}

For a small reproducible illustration take $q=11$ and parameters
$0,1,\ldots,6,u$. For $u=7,8$ the respective counts excluding zero
are $40510,41010$. Here is a direct finite calculation independent of
the general proof. For each four-set $A$ form a row with entry
$\prod_{j\in A\sm\{i\}}(t_i-t_j)^{-1}$ at $i\in A$ and zero elsewhere.
This is the circuit relation by interpolation of quadratics.
Keep just the first five entries, denoting this row by $v_A$.
These coordinates identify $\ker N$ with $\F_{11}^5$ since the last
three columns of $N$ are independent. The count is the following sum over
$161050$ nonzero five-tuples.
\[
 \sum_{y\in\F_{11}^5\sm\{0\}}
 \left(1-\prod_{\substack{|A|=4\\1\in A}}
 \bigl(1-[v_Ay=0][v_{\bar A}y=0]\bigr)\right).
\]
Here brackets are zero-one indicators and the sum and product of
indicators are taken over the integers.

\heading{Circuits force long lists}\label{sec:examples}

Write $C_n$ for a circuit on $n\ge1$ elements and $s=2^h$. Then
\begin{equation}\label{eq:circuitloss}
               a_h(C_n)=\lceil n/s\rceil-1 .
\end{equation}
The lower bound is Lemma~\ref{lem:cyclic}. Partition into
$\lceil n/s\rceil$ blocks of size at most $s$ and take a direct sum
of circuits on the blocks. This is a quotient since the only
dependence of $C_n$ is on the full set. Each summand fits. Thus
$C_{(k+1)s+1}$ is minor minimal with loss exceeding $k$ if $h\ge1$.

\begin{proposition}\label{prop:many}
If $n=(a+1)s$ with $a,h\ge1$, the optimal quotients are pairwise
incomparable and are in bijection with partitions into $a+1$
blocks of size $s$. There are
\[
             \frac{n!}{(s!)^{a+1}(a+1)!}
               =2^{\Theta(2^h a\log_2(2a))}
\]
of them. Each is realized by exactly one kernel in every
representation.
\end{proposition}
\begin{proof}
Every optimum is cyclic of nullity $a+1$. Its fundamental circuits
at any basis cover the ground set, since an uncovered basis element
would be a coloop. Thus all $a+1$ circuits have size $s$ and are
disjoint. Their ranks add to the full rank, giving the asserted
direct sum. A different partition makes some whole block independent.
The count is between $((a+1)!)^{s-1}$ and $(a+1)^n$. For the lower
bound arrange the labels in $s$ rows and match each later row
bijectively to the first.

Rescale the columns so their sum is zero. In a projection giving
the indicated direct sum the sum on each block must vanish
separately. The original block sums have rank $a$ since their only
relation is the total sum. Their span is the unique possible kernel,
and projecting out that span realizes the direct sum by rank.
\end{proof}

At $h=1$ the blocks are pairs. This is the pairing example of
\cite[\S6]{Packing} on the dual $U_{1,2a+2}$.

\step{Sharpness of the label bounds}
For $a,h\ge1$ take a direct sum of $a$ circuits of size $2s$ and prescribe two
halves in each. Every column basis contains one full half of each
circuit, and expressing its block sum requires all $s$ coordinates.
This forces the support bound $as$ of Theorem~\ref{thm:tests}.
If a label $x$ is omitted from the union of a sufficient conjunction
satisfied by this optimum, change just its summand's projection to
the line of a column in the opposite half. Off $x$ ranks can only
decrease. The opposite half is still dependent and the remaining
first half was free and separate. But the new projection has a
circuit of size $2s-1>s$, a contradiction. This forces $2as$ labels
even for positive tests merely certifying success. Also all sets
of fewer than $s$ elements were independent, forcing the individual
size bound for dependence tests.

\subheading{The entire one-rank problem on a circuit}
Let $n\ge2$, $d=\lceil\log_2 n\rceil$ and now $h=d-1$.
\begin{proposition}\label{prop:partitions}
Extensions by a spanned nonloop correspond to partitions into at
least two blocks. A set spans the new point precisely when its
complement is contained in one block. Finer partitions are higher
in the order. Progress is equivalent to having a refinement into
$L+2$ blocks, $0\le L\le h$, orderable with
\begin{equation}\label{eq:blocksizes}
 |B_i|\le2^{h-i}\ (1\le i\le L),\qquad
                 |B_{L+1}|,|B_{L+2}|\le2^{h-L}.
\end{equation}
For a maximal progressive partition its gap is the number of blocks
minus one, and its minimum test count is the number of nonsingleton
blocks or one, whichever is larger.
\end{proposition}
\begin{proof}
The projected matroid $P$ has no coloops and has rank $n-2$.
Its dual is loopless of rank two. The dual rank formula
$r_P(Y)=|Y|-2+r_{P^*}(\bar Y)$ gives the spanning rule with the
parallel classes of the dual as blocks. Conversely represent the
circuit over $\Q$ with sum zero, and use a vector of coefficients
constant on the blocks and distinct across them. Adding a constant
to all coefficients is the only ambiguity, so the rule holds and
every partition occurs.

Apply Lemma~\ref{lem:ordinary} to $P$. Dually the two children
are restrictions of $P^*$ followed by duality, and the cost is the
sum of the two restriction ranks minus two. Call a part pure if
it meets a single class. Its private matroid is a circuit. At
height $h$ we have $n>2^h$. A split into two impure parts would
cost two and leave two cyclic children of nullity two, each of
size at most $2\cdot 2^{h-2}$, impossible (also if $h<2$).
Two pure parts cost zero and finish the process. With one pure
part, pay one and remove at most $2^{h-1}$ labels, leaving more
than $2^{h-1}$ for height $h-1$. This proves necessity, since the
removed part may be a proper subset of a class. At height zero
only two singleton classes work. Conversely separate the first $L$
blocks of the refinement at cost one apiece, then the last two for
free. Coarsening preserves progress.

For a maximal partition the canonical space over $\Q$ consists of
coefficients constant on each block modulo constants, giving the
gap. Testing the complements of all nonsingleton blocks suffices,
using $E$ if there are none. Indeed singleton complements already
span $M$. Each nonsingleton block must have a label omitted by some
test, or splitting that block gives a strict refinement still
satisfying all tests. One test can omit from only one block. At
least one is needed to exclude the coloop.
\end{proof}

For each $1\le g\le d$ fill the bounds \eqref{eq:blocksizes} at
$L=g-1$. This gives $n=2^{d-1}+2^{d-g}$ of depth $d$. The total
permitted size decreases strictly with $L$, precluding any strict
progressive refinement. When $g<d$ all blocks are nonsingletons.
When $g=d\ge2$ exactly the last three are singletons, and at
$d=g=1$ both are. This proves sharpness in Theorem~\ref{thm:one}.

\subheading{How many directions over a field?}
For $n=2^d$, $d\ge1$, there are precisely $\tfrac12\binom n{n/2}$
progressive lines over every field. For $C_2$ the whole span is
the unique line and projecting it out gives rank zero. For $d\ge2$
apply Proposition~\ref{prop:many} at loss one.
Their coefficient vectors are indicators of halves, up to scaling
and addition of a constant. Any two distinct divisions have all
four intersections nonempty. Over a field with $c\ne0,1$, the sum
of one indicator and $c$ times the other takes at least the three
values $0,1,c$. Thus a linear subspace contained in the union of
the lines (including zero) can include at most one of them.
Over $\F_2$ lift a basis of such
a subspace of dimension $j>0$ to indicator rows. Every nonzero
combination has weight $n/2$. Each nonzero column contributes
$2^{j-1}$ ones across all combinations, so there are $n/2^j$ zero
columns, a positive integer. At most $n-1$ lines are covered. For
$n=4$ the three lines together with zero are indeed a plane.
Thus even an arbitrary subspace description can need
$2^{\Omega(2^d)}$ members over any fixed field.

\begin{corollary}\label{cor:vectors}
Among representations of matroids of depth $d$ over $\F_q$, the
largest possible number of nonzero progressive vectors is
$2^{\Theta(2^d)}(q^d-1)$ as $d$ grows, uniformly in $q$.
On the circuit of size $2^{d-1}+1$ every nonzero vector in the
column span is progressive over $\F_2$ and $\F_3$.
\end{corollary}
\begin{proof}
The upper bound follows from Theorem~\ref{thm:one} and the list
bound in Theorem~\ref{thm:length}. Set $m=2^{d-1}$ and take
$C_{m+1}$. For $q\ge2d$ use the saturated partitions of
gap $d$ above. For $d\ge3$ the unique largest block can be any
$m/2$-set, giving at least $\binom{m}{m/2}$ partitions. Distinct
coefficients on their $d+1$ blocks modulo shifts give
$\prod_{i=1}^d(q-i)\ge(q/2)^d$ distinct vectors per partition.
For $q<2d$ every two-block partition works, yielding
$(2^m-1)(q-1)$ vectors, sufficient since $d\log_2(2d)=o(m)$.
In fact every nonconstant choice of coefficients taking at most
three values works. For three classes each of size at most $m/2$,
take $L=1$ in \eqref{eq:blocksizes}. Otherwise remove $m/2$ entries
of the largest class at cost one and apply induction to the
remaining $m/2+1$ labels, starting with $d=1$ where three classes
are impossible. Thus over $\F_2$ and $\F_3$ the entire
$m$-dimensional span works, although each canonical space has
dimension at most $d$.
\end{proof}

\heading{A common restriction and unique maximal lifts}\label{sec:transport}

To construct the list on a small restriction, we need it to
witness the minimum loss and retain the order tests for every
maximum.

Already \cite[Theorem~7.1]{Oracle} implies that one small set
can test progress of any \emph{given} extension. Keep a restriction
$A$ of full depth $d$ and use that theorem again protecting $A$
to get $Z$, both of size $2^{O(d+1)}$. If a nonloop extension
passes on either input, $A$ must span the point, or contracting
it would leave $A$ unchanged. Then the contraction is a quotient
whose entire loss occurs on $A$. The cited theorem preserves its
depth on $Z$, so the two answers agree. The additional question
here is what can be recovered from maxima constructed on $Z$.
The next two examples distinguish the guarantees.

\roomfor{6}
\begin{example}\label{ex:triangles}
Take the columns $u,x,u+x,y,u+y$ with $u,x,y$ independent. The
minimum loss at height one is one. The unique optimum kills $u$
and leaves two parallel pairs. Indeed each old triangle stays cyclic
and hence has rank at most one in a direct sum of parallel classes.
If $u$ survived, the two triangles together would have rank at most
one. With $u$ a loop, rank two forces both pairs. Either triangle
alone witnesses the same loss but the trace on it is strictly below
its own maximum, in which all three labels are parallel nonloops.
\end{example}

\begin{example}[Even a bijection need not transfer tests]\label{ex:reflection}
Over $\Q$ take a triangle $T=\{u,v,u+v\}$ and add
$x=w,\ y=w+u+2v$, with $u,v,w$ independent. Projecting out
$u+2v$ gives two parallel classes $T,\{x,y\}$ at loss one.
This is the unique optimum at height one. Indeed $T$ must have
rank one by cyclicity and the loss bound. Each of $x,y$ raises
its rank since $T$ with either spans the input. They must therefore
be parallel to one another. No $t\in T$ can be a loop since
$\{t,x,y\}$ was independent.

Delete $x$. We have a triangle and a coloop, so the trace is the
unique maximum. Thus restriction gives a bijection of maxima.
But projecting out $u$ instead gives a quotient whose trace is
below this maximum, while on the full input $v,x,y$ become a
triangle. The full quotient fails the height bound. In geometric
terms the line of successful directions has expanded to a plane
on restriction even though the number of components stayed one.
\end{example}

We give a restriction theorem that also permits later use inside a
larger input. For a local matroid $M$ on $E$ and protected $A\subseteq E$,
call $\widehat M$ on $U=E\od Q$ \emph{compatible} if, writing
$\hat r$ for its rank,
\[
   \widehat M\res E\text{ is a quotient of }M,\qquad
   \hat r(U)-\hat r(A\cup Q)=r(E)-r(A)
\]
as in \cite[\S4.3]{Oracle}. For an ordinary extension this
means that the old and outside labels are separate summands after
contracting $A$. In general, for local labels $B$ and $Y\subseteq U$,
\begin{equation}\label{eq:localgain}
  \hat r(Y\cup B)-\hat r(Y)
       \le r((Y\cap E)\cup B)-r(Y\cap E).
\end{equation}
Drop the outside labels from the conditioning set and apply the
quotient inequality. If $Y$ contains $A\cup Q$ there is equality,
since along any chain from $A\cup Q$ to $U$ the losses in these
inequalities sum to zero. In particular compatibility persists
under local deletions outside $A$ and on enlarging $A$.

\roomfor{20}
\begin{theorem}[Common restriction]\label{thm:restriction}
Suppose $a_h(M)\le k$ and put $H=h+k$. There is a restriction to
$Z\supseteq A$ of size at most
\begin{equation}\label{eq:coresize}
 (1+|A|)2^{O(H+1)},\qquad
 (1+|A|)(H+2)^{O(h+1)}\quad\text{also if $M$ is representable}.
\end{equation}
For every compatible $\widehat M$ put $V=Z\cup Q$.
\begin{enumerate}
\item At any $t\ge h$ each partial tree for $\widehat M\res V$
of height at most $t$ lifts to one for $\widehat M$ within height
$t$ with unchanged loss. In particular the minimum losses agree.
\item At any $t\ge0$ such that $a_t(\widehat M\res(A\cup Q))
      =a_t(\widehat M)$,
restriction is a bijection
$\PP_t(\widehat M)\to\PP_t(\widehat M\res V)$. For a maximum $p$
on $V$ and its inverse $\bar p$, every quotient $p'$ on $U$ of the
same loss satisfies
\begin{equation}\label{eq:transfer}
              p'\le\bar p\qquad\Longleftrightarrow\qquad
                              p'\res V\le p .
\end{equation}
A full tree of $p$ within budget yields such a tree for $\bar p$.
\end{enumerate}
Two applications on the original input, the second protecting the
survivors of the first, give both conclusions simultaneously at all
$t\ge h$ without the witness hypothesis, within the same bounds.
\end{theorem}

The bijection concerns \emph{maxima}. Equation~\eqref{eq:transfer}
tests a given full-input quotient. A visible maximum can also have
lower optimal lifts. A nonmaximal optimum need not lift at all.
An example adapted from the AI-assisted review of this manuscript
illustrates both possibilities.

Over $\Q$ take $w(t)=(1,t,t^2)$ for $t=\pm1,\pm2,\pm3,4$ and
add $x=(0,1,0)$. By determinants the only dependent triples are
$P_i\cup\{x\}$ for $P_i=\{w(i),w(-i)\}$, $1\le i\le3$.
A positive-capacity set has nonspanning exterior of size at most
three. Thus any two such sets intersect, even after deleting $x$.
Partial trees are paths. At height two each input has a unique
maximum, its uniform rank-two truncation, and \eqref{eq:transfer}
holds.

On the visible $U_{3,7}$ take its uniform rank-two maximum or
make just $w(1),w(2)$ parallel. Both lift with $x$ a singleton
class or parallel to $w(4)$. Indeed for a loopless input a loopless
rank-two matroid is a quotient precisely when its classes are input
flats, by comparing single-element increments. Now take $P_1,P_2$
as the only nonsingleton classes instead. Both are visible flats.
A lift would put $x$ in both rank-one closures, forcing a loop.
Then loss one on $x$ forces rank at most one on $P_3\cup\{x\}$,
a contradiction.

A useful feature of the proof is that a lift needs only the local
matroid and the visible labelled tree. The outside rank and the
quotient on the visible labels need not be queried. We isolate the
tree argument, adapted from the relocation for ordinary depth in
\cite[Theorem~7.1 and Section~7]{Oracle}. The important extra
requirement is control of the exterior in the \emph{visible}
quotient, even when some of its labels move.

\roomfor{13}
\begin{lemma}[One deletion]\label{lem:move}
Given a quotient of $M$ of loss at most $k$ and depth at most $h$,
one can choose successive deletions outside $A$ down to \eqref{eq:coresize}.
At each step write $M$ for the current local input and $x$ for the
chosen label. For every $\widehat M$ on $U=E\od Q$ compatible with
this $M$ and $A$, put $V=U\sm\{x\}$,
$D^-=D\sm\{x\}$ and $\Delta=\hat r(U)-\hat r(V)$.
Let $p$ be any quotient on $V$ of $\widehat M\res V$ such that
$\hat r-p$ attains its maximum on $A\cup Q$. From a partial
tree for $p$ of height at most $t$ one can, if $t\ge h$ or the tree
is full for $p$, construct a tree on $U$ within height $t$ with
$\Delta$ more edges, such that each
branch of size $m'$ and exterior $D$ satisfies
\begin{equation}\label{eq:move}
 m'\le p(V)+\Delta-p(D^-)-\bigl(\hat r(D)-\hat r(D^-)\bigr).
\end{equation}
Only the local input, the saved deletion data, the height limit
and the tree are used.
\end{lemma}

We prove the lemma in Appendix~\ref{sec:move}. The final difference
charges $x$ at the \emph{new exterior}. It can be one even when
$\Delta=0$. Allowing labels to move gives the single exponential
size bound.
\begin{proof}[Proof of Theorem~\ref{thm:restriction}]
With $p=\hat r\res V$, \eqref{eq:move} is precisely the partial-tree
test. Reversing all deletions gives (i), since restriction cannot
increase the minimum loss.

For (ii) work at one deletion. Denote the common optimum loss by
$a$. Every full optimum on $U$ has its full loss on $A\cup Q$
by the witness hypothesis and minor monotonicity, and restricts to
an optimum on $V$. The same argument ensures that a maximum $p$
on $V$ satisfies the hypothesis of Lemma~\ref{lem:move}. Lift a
full tree of $p$. The right side of \eqref{eq:move} is at most
$\hat r(U)-\hat r(D)$, so the new tree is partial for $\widehat M$
of loss $a$. Let $\bar p$ be its greatest quotient.

If $p'\res V\le p$ and $p'$ has loss $a$, then
$p'(D)\le p(D^-)+\hat r(D)-\hat r(D^-)$ by comparison of increments.
Thus \eqref{eq:move} makes the new tree full for $p'$, proving
$p'\le\bar p$. It remains to show $\bar p\res V=p$.
For $Y\subseteq V$ the term in \eqref{eq:antichain} for a branch
$X=U\sm D$ satisfies
\begin{align*}
 m'+\hat r(D)-\hat r(D\cup Y)
 &\le p(V)-p(D^-\cup Y)+\Delta\,\mathbf1_{\{x\in X\}}\\
 &=\nu_p((X\cap V)\sm Y)+\Delta\,\mathbf1_{\{x\in X\}}.
\end{align*}
Indeed add $Y$ to $D^-$ first, using the quotient inequality,
then add $x$ if needed, gaining at least $\Delta$. An antichain
counts $x$ at most once. Summing gives
$\bar p(U)-\bar p(Y)\le p(V)-p(Y)+\Delta$, so the trace dominates
$p$. It is optimal and $p$ is maximal, proving equality.

We have obtained the greatest full optimum among those tracing
below $p$. Any larger optimum would also trace to $p$, so $\bar p$
is maximal. Conversely every full maximum traces below some visible
maximum and hence equals its lift. This gives uniqueness and
\eqref{eq:transfer}. The conclusions compose under successive
deletions. In applying the reverse implication in \eqref{eq:transfer}
to several deletions, a trace below the final maximum already has
the full loss, which therefore persists at all intermediate stages.
Finally the first retained set together with $Q$
witnesses the minimum at every $t\ge h$ by (i). Protect it in a
second application to obtain the last assertion.
\end{proof}

In particular, with no outside labels, all tests in
Theorem~\ref{thm:tests} can be taken on one set of the size in
\eqref{eq:coresize}. The shortened first test forces loss $a$ on
that set, hence also on $E$ for a quotient promised total loss
\emph{at most} $a$.

\begin{corollary}[The same families on the restriction]\label{cor:fixedspace}
In a representation let $V_Z$ be the span of the labels surviving
the two applications with no outside set. At the common loss $a$
the inclusion $\Gr(a,V_Z)\hookrightarrow\Gr(a,V_{\rm full})$
identifies each $\GG_p$ with $\GG_{\bar p}$, also after scalar
extension. Here $V_{\rm full}$ is the full column span.
\end{corollary}
\begin{proof}
By \eqref{eq:projection} every successful kernel lies in $V_Z$,
since the whole loss occurs on $Z$. For any $a$-space in $V_Z$,
the restrictions of its projected ranks are exactly its projected
ranks in $V_Z$. Now use \eqref{eq:transfer}.
\end{proof}

This preserves the families and all their intersections. Exact
attainment of their greatest ranks can still change. For example
keep just three points of the projective line over $\F_q$ with
$q\ge3$, at height one. Both inputs have the whole projective line
of kernels and a unique maximum. The maximum on three points is
attained over $\F_q$, while the full one is not.

\step{Preservation of profiles at loss one}
When the common loss is one the profiles and gaps in
\eqref{eq:profile} are preserved as well. Write $q$ for the visible
profile and $\bar q$ for the lifted one, using the trees above.
Each tight exterior $D$ in the lift has $D^-$ spanning the point
in the visible extension by \eqref{eq:move}. Thus $q$ agrees with
$\hat r$ in visible increments over $D^-$, which dominate the
increments of $\hat r$ over $D$. Since the maximal tight branches
are disjoint, $q-\bar q\res V$ is nondecreasing. In reverse, by
equality of the trace each visible tight exterior spans the point
also in the lift. So $\bar q$ agrees with $\hat r$ in increments
over it. Disjointness now gives the opposite inequality on
increments. The profiles agree on $V$, and the gaps agree since
$V$ itself spans the new point. In particular the sharper tests
of Theorem~\ref{thm:one} transfer whenever $h=d-1$ and the
minimum is one.

\heading{Searching and bounding the full list}\label{sec:listing}

Set $H=h+k$, $K=(k+1)2^h$, $L(k)=k\log_2(2k)$ for $k\ge1$ and
$L(0)=0$. Write $F(h,k)=2^h L(k)+k^2$, dropping $k^2$ for
representable matroids. The same search gives both bounds.
Here $m$ is the local number of labels. We will bound the list
length independently of $m$.

\subheading{Fixing the residual matroid}
We recall two facts from \cite[Lemmas~5.1 and~5.3]{Oracle}, giving
the proofs and the modification for loss. Suppose disjoint nonempty
$P,Q$ are prescribed in parts $A,B$, with $S=P\cup Q$. Require
\begin{equation}\label{eq:complete}
                    \lambda_M(P,Q)=\lambda_M(A,B)=b .
\end{equation}
Assign each component $C$ of $M/S$ to either side for which it
qualifies. It qualifies on the first side exactly when
$r_{M/P}(C)=r_{M/S}(C)$, and analogously for the second side.
This gives all completions. Indeed for $A'=A\sm P$, $B'=B\sm Q$,
\[
 r_{M/P}(A')+r_{M/Q}(B')\ge r_{M/S}(A')+r_{M/S}(B')
                             \ge r_{M/S}(E\sm S).
\]
Equality throughout is precisely \eqref{eq:complete}. The second
equality keeps components intact. The first passes to subsets by
monotonicity of the loss under contraction. Conversely individual
equalities give equality on their union by subadditivity.

All completions have the \emph{same labelled residual rank}
\begin{equation}\label{eq:sameres}
   r_{D_{A,B}}(Y)=\lambda_M(P\cup Y,Q\cup Y)-b .
\end{equation}
Indeed in $M/P$ the sets $A',B$ separate summands since
$\lambda_M(P,B)=b$. Their ranks are those of $M/S$ on $A'$ and
$M/A$ on $B$. Add this identity to its counterpart for $M/Q$
and subtract the rank in $M/S$, treating contracted labels as
loops. Expanding gives \eqref{eq:sameres}.

Fix a basis $D$. For any split of cost $b>0$ extend $D\cap A,D\cap B$
to bases on the respective sides, using $b$ new labels in total.
Let $S$ be the union of their fundamental circuits at $D$. Its
two parts $P,Q$ are independent, and $D\cap S$ is a basis of $S$,
so $\lambda_M(P,Q)=b$. In particular neither part is empty.
In $M_A$, $P$ is cyclic of nullity $b$, since each member is
spanned by the others together with $B$, and
$\lambda_M(P,B)=b$. The same holds on the other side.
If the two private quotients have height at most $h-c$ and losses
at most $i,j$, their restrictions to $P,Q$ are still cyclic and
have nullities at most $b+i,b+j$. Lemma~\ref{lem:cyclic} gives
\begin{equation}\label{eq:sizes}
                 |P|\le (b+i)2^{h-c},\qquad
                 |Q|\le (b+j)2^{h-c}.
\end{equation}

\subheading{The local algorithm}
We extend the split search of \cite[Proposition~5.5]{Oracle} to
positive loss and full listing. Return the minimum loss and all maxima
with trees, reporting failure above $k$. At height zero the only candidate is
the all-loop quotient, of loss $R$. When $R\le h$ return the input
with a path. For a direct sum solve each component at $h,k$ and
check the sum of losses before multiplying lists.
Otherwise the input is connected of rank $R>h>0$. Include a
path of length $h$ as a candidate if $R\le H$. At cost $b=H$ a
feasible split forces $c=h$ and both private ranks zero, hence
$R=H$, already covered if optimal by that path.

For $1\le b<H$ try all choices
\[
       0\le c\le\min(h,b),\qquad i\ge j\ge0,\qquad
                            i+j=k-b+c .
\]
Guess $b$ nonbasis elements and form $S$ as above. Discard it if
larger than the sum of \eqref{eq:sizes}. Enumerate its divisions
into two nonempty independent parts respecting those bounds.
For each take just \emph{one} completion if possible. Solve
\emph{each component of the entire residual matroid} with height
$h-c$ and loss budget $i$. Require every call to succeed and the
sum of the returned losses to be at most $i+j$.

Lift each product of component maxima by $c$ towards~$r$ and
prepend $c$ common edges to their trees. This gives exactly the
rank in \eqref{eq:normalized} for the assembled tree, by
\eqref{eq:postorder}. Keep the least loss, remove duplicates and
filter by Theorem~\ref{thm:greatest}.

Indeed at any useful split in Theorem~\ref{thm:split} orient the
parts and choose $i,j$ covering the actual private losses, allowing
unused budget in the larger allowance. Each component then needs
at most $i$. A different completion may violate the guessed
allocation to \emph{sides}, but \eqref{eq:sameres} fixes the whole
residual matroid and all its components. Hence the required product
and its parent rank still occur. Conversely every accepted product
is feasible with its computed loss. This proves correctness by
induction. The same search for $k=0$ needs just one successful
tree, since the only possible quotient is the input. This supplies
the ordinary depth searches needed in Appendix~\ref{sec:move}
independently of any list bound.

\subheading{List length and running time}\label{sec:length}
Choose the smaller-budget part $Q$ first. By the binomial sum
bound $\sum_{l\le t}\binom{N}{l}\le(eN/t)^t$ for $1\le t\le N/2$,
or by using all subsets otherwise, the binary logarithm of the
number of divisions costs at most a constant times
\begin{equation}\label{eq:entropy}
       (b+j)2^{h-c}\left(1+\log_2\frac{2b+i+j}{b+j}\right).
\end{equation}
For $k\ge1$ this is
$O(2^h L(k)-2^{h-c}(L(i)+L(j)))$. Indeed at $c=0$,
$2b+i+j\le2k$, $j\le k/2$ and
\[
    L(k)-L(i)-L(j)\ge b\log_2(2k)+j\log_2(k/j),
\]
with zero last term at $j=0$. Apply this separately to the
coefficients $b$ and $j$ in \eqref{eq:entropy}. At $c>0$ even all
the labels in \eqref{eq:sizes} cost at most $2(k+c)2^{h-c}=O(k2^h)$,
and at least half of $2^h L(k)$ is available by superadditivity.

\roomfor{6}
\begin{theorem}\label{thm:length}
At actual loss $k$ the number of maxima is at most $2^{O(F(h,k))}$.
For threshold $k$ the local search takes time
\[
              2^{O(2^h+F(h,k))}(m+1)^{O(H+1)}.
\]
It can use just $(m+1)^{O(H+1)}$ independence queries, including
construction of the sparse tests.
\end{theorem}
\begin{proof}[Proof of the length and time estimates]
For the length prove a bound $2^{C F(h,k)}$ by induction on $H$,
with $C$ an absolute constant. Zero height or loss gives one rank.
For counting only, use Theorem~\ref{thm:restriction} twice with no
outside labels to work on a set of size $m$ satisfying
$\log_2(m+1)=O(H+1)$, also $O((h+1)\log_2(H+2))$ in the
representable case. Only the current top choices use this bound.
For several positive-loss components multiply the inductive bounds
by superadditivity. For one, proceed in that component on the same
small input.

For a successful split the component losses $k_s$ satisfy $k_s\le i$,
$\sum_s k_s\le i+j$. Thus
\[
       \sum_s F(h-c,k_s)\le F(h-c,i)+F(h-c,j).
\]
Indeed by convexity concentrate the losses into a largest part up
to $i$ and combine the remainder. Each call has combined budget
$h-c+i=H-b-j\le H-b$. Thus $h-c+k_s\le H-b$ for each component,
and we may apply induction at its actual loss. Representability
persists since the components are minors.

The logarithmic cost of the guesses, including $O(b\log_2(m+1))$
for the nonbasis labels, is at most an absolute constant times
\begin{equation}\label{eq:decrease}
                 F(h,k)-F(h-c,i)-F(h-c,j).
\end{equation}
For general matroids use $k^2-i^2-j^2\ge (b-c)k$. If $c=0$ the
remaining $O(bh)$ is covered by $2^h b\log_2(2k)$. If $c>0$ the
remaining $O(ck+bh)$ is $O(2^h k)$ since $b\le k+h$.
For the representable bound use
$(h+1)^2\log_2(H+2)=O(2^h\log_2(2k))$, with the same cases.
The decrease also covers the logarithm of the polynomial number
of parameter choices and the path option. Taking $C$ sufficiently
large gives the asserted bound on the sum of products.

For time we count search paths as in \cite[Proposition~5.5]{Oracle}.
Cap budgets by the local input size. No further compression is needed.
Along a path costs $b$ sum to at most $H$ and there is at most one
component step between positive costs. Record all parameters, the
guessed labels and the component followed using $O((H+1)\log_2(m+1))$
bits. Division costs telescope by \eqref{eq:entropy}. At $k=0$
we have $b=c$ and the division cost is $O(b2^{h-b})$, bounded by
$O(2^h-2^{h-b})$. Thus even including failed guesses there are
$2^{O(2^h(1+L(k)))}(m+1)^{O(H+1)}$ nodes. At each, take products
only after the budget checks, using already filtered lists. The
true list bounds just proved and convexity control these products
even for nonoptimal choices. Pairwise comparisons and polynomial
work per candidate fit the time bound.
\end{proof}

\subheading{Sharing the queries}\label{sec:table}
\begin{proof}[Proof of the query estimate in Theorem~\ref{thm:length}]
As in \cite[Lemma~5.4 and Proposition~5.5]{Oracle}, use one exchange
table throughout the search. At one local basis $D$ store all
independence answers for equal exchanges of up to $12(H+1)$ labels.
A table of radius $t$ determines
\[
                         e(Y)=r(Y)-|D\cap Y|
\]
truncated at $t$. Indeed $e(Y)\ge j$ if and only if $j$ outside
labels of $Y$ can replace $j$ labels of $D\sm Y$. Extend $D\cap Y$
first in $Y$, take $j$ additions and complete using $D$. We use a
saturated answer as exact only with a separate upper bound.
The function $e$ is nonnegative and submodular, hence subadditive
on unions. Also $e(Y)\le\beta_M(Y)$ by independence of $D\sm Y$.

Every recursive input is $M_X$ for some $X$. At combined budget
$H'$ it satisfies
\[
            e(\bar X)=|D\cap X|-\nu_M(X)\le H-H'.
\]
Indeed the child values sum to the parent value plus $b$ at a
split, or just the parent value at a direct sum. The child budget
is at most $H'-b$ in the former case. Use a local basis $D_X$
inside $D\cap X$, which spans after contraction. For
$Y\subseteq X$, $e(\bar X\cup Y)\le e(\bar X)+|Y\sm D|$.
Thus the table suffices for basis and fundamental circuit tests.
The fundamental graph joining a nonbasis label to the basis labels
it can replace gives the components. Indeed no fundamental circuit
crosses a direct sum, and in each graph component the basis labels
span, forcing additivity.

For completion in the current matroid, $D_X\sm S$ is a basis
after contracting $S$, so its components need at most $b+1$ labels
outside $D$ per test. For each such component $C$ its basis part
is independent also after contracting $P$. The assignment test
just asks whether $P$ and that basis part together span each member
of $C$, again at most $b+1$ extras. The same applies to $Q$.

For comparisons we adapt the tree check of \cite[Lemma~5.6]{Oracle}.
Every branch cut in a full tree of height $l$ has connectivity
at most $l-1$. Indeed the paths of its labels use at most its own
edges and the strict ancestors of the entering edge. Subtract its
capacity using \eqref{eq:capacity}. Pad each candidate partial tree
in a call to a full one of height at most $H'$. By \eqref{eq:budget}
or directly in the contracted matroid, the branch exteriors with
$\bar X$ included have $e\le H$. For the direct calculation use
$e(\bar X\cup Y)\le e(\bar X)+r_X(Y)-|D_X\cap Y|$ and
$r_X(Y)-|D_X\cap Y|\le\beta_{M_X}(Y)$.
Thus comparisons by \eqref{eq:postorder} use only unions of two
sets of excess at most $H$.

Keep the successful recursive descriptions, grouping zero-loss
summands. In Theorem~\ref{thm:tests} each exterior basis uses at
most $H$ extra labels along its path by \eqref{eq:charging}. For
Theorem~\ref{thm:one}, evaluate each short-tree profile directly
as the sum of private ranks at the maximal tight branches.
Testing a singleton for a profile loop therefore adds at most one
label to an accessible exterior. If a terminal set $I$ is needed,
greedily take a private independent set of profile loops. Choose
the initial basis containing $I$ inside $D\cup I$, at most
$d=h+1\le H$ further extras. Along the path use the respective
parts of that basis and the split additions, trying one extra
label at a time. Evaluating \eqref{eq:postorder} on subsets of
the resulting test bases adds just one branch exterior to such a
set. All these operations therefore fit the stated radius, including
extraction of circuits. The table costs $(m+1)^{O(H+1)}$ queries
and even scanning it per lookup fits the claimed time.
\end{proof}

The same table suffices to restore \emph{every} listed tree through
one deletion, with its own local basis at the time of deletion.
The connectivity verification for the adaptive choices is in
Appendix~\ref{sec:restorecost}.

\heading{From the local search to the input oracle}\label{sec:guide}

A direct pass over all labels at every recursive call could be
expensive. We use the basis forest of \cite[Section~8]{Oracle}.
We give the details, including the changes needed to produce the
whole list. In this section $n=|E|$. An oracle query costs one
step, with polynomial set and tree bookkeeping accounted for
separately.

\roomfor{14}
\begin{theorem}[Listing with an oracle]\label{thm:oracle}
For $h,k\ge0$ a deterministic algorithm returns a minor-minimal
obstruction if $a_h(M)>k$. Otherwise it returns $a_h(M)$,
all maximal optimal quotients by rank formulas, a common tree for
each lower set and the tests of Theorem~\ref{thm:tests} when the
loss is positive. Its time and independence-query bounds are
\begin{align}
 &2^{O(2^h(1+L(k))+k^2)}(n+1)^{O(1)},\label{eq:time}\\
 &2^{O((H+1)^2)}(n+1)+O(K(n+1)\log_2(n+2)),\label{eq:queries}
\end{align}
respectively. With a rank oracle omit the second summand in
\eqref{eq:queries}. For representable matroids drop $k^2$ in
\eqref{eq:time} even without a representation. The tests together
use only $2^{O(H+1)}$ distinct labels.

At height one, using \cite[Theorem~11]{Packing}, we can drop $k^2$
for all matroids and replace the first term of \eqref{eq:queries}
by $2^{O(k\log_2(k+2))}(n+1)$. All preceding bounds hold
independently of that theorem.
\end{theorem}

Each rank formula is encoded by its labelled tree via
\eqref{eq:postorder}, with $O(n+1)$ vertices. Given a subset, one
can evaluate the formula with $O(n+1)$ rank queries by computing
the two exterior ranks at each edge. No rank table on the full
power set is part of the output. The time bound includes writing
the trees and tests. The smaller query bound concerns their
construction, independent of any later evaluations. For unknown
loss $a$, try $0,1,2,4,\ldots$ through first success. For $a>0$
this stops at $a\le k<2a$. Summing the support costs geometrically
gives the same bounds in terms of $a$, including the query bounds.

\subheading{A forest from one basis}
At $h=0$ compare the rank with $k$, using $k+1$ independent labels
as a minor certificate on failure. Thus assume $h\ge1$. Find a
basis $D$ greedily. The support $S_e$ of $e\in E\sm D$ is its
fundamental circuit without $e$. Recover it by bisection, as in
\cite[\S2, Case~1]{Nguyen} and \cite[Algorithm~2]{CLSSW} for
exchanges. By \cite[Lemma~1]{AR},
$S_e$ meets $X\subseteq D$ precisely if $(D\sm X)\cup\{e\}$ is
independent. Stop at $K$ members of a
support and scan all of $D$ for that circuit. Otherwise we have
all supports. This takes $O(K(n+1)\log_2(n+2))$ independence
queries. Appendix~\ref{sec:rank} gives the rank-query alternative.

Make each support a clique on $D$. In each connected component
remove a nonempty support, placing its vertices on a path and
recursing on the remaining components below its last vertex.
After the initial removal always use the remaining part of a
support meeting both the preceding removed block and the current
component. Such a support exists by connectedness before that
removal. Its remaining vertices belong to this same component.
An isolated vertex without support stands alone. All supports
are chains in the resulting forest.

Here is the height argument of \cite[Lemma~8.1]{Oracle}. Along
successive nonempty blocks $R_0,\ldots,R_i$ let $e_j$ be their
nonbasis labels and choose $v_j\in R_j\cap S_{e_{j+1}}$ for
$j<i$. We can exhibit a circuit of size at least $|R_i|+i+1$.
Start with the fundamental circuit of $e_i$. For $j=i-1$ down
to $1$ the current circuit contains $v_j$. The original fundamental
circuit of $e_j$ misses later blocks and is still fundamental at
the current basis. If the current circuit contains $v_{j-1}$,
keep it and count $v_j$. Otherwise exchange $v_j$ for $e_j$ in
the basis and count $e_j$. The new fundamental circuit of $e_i$
contains the symmetric difference of the two preceding circuits.
Indeed it must use $e_j$ by uniqueness, and eliminating each of
$e_i,e_j$ against its old circuit must produce the other old
fundamental circuit. This gives $v_{j-1}$ and preserves $R_i$
and all later counted labels. Finally count $v_0$ for $i>0$ and
$e_i$.

Thus unless a circuit longer than $K$ can be exhibited, the blocks
have $|R_i|\le K-1-i$, and the forest height in vertices is at
most $\binom K2$. If this height is exceeded, use a violating
prefix. Each required membership test is one basis exchange query,
and a final scan recovers the circuit in $O(n)$ queries. Any such
long circuit, also one found in a minor, can be restricted to and
contracted down to $C_{K+1}$, a minimal failure by
\eqref{eq:circuitloss}.

\subheading{Two passes}
Add a dummy root and place each nonbasis label at the deepest
vertex of its support, at the dummy root for empty support. This
placement guides only the order of processing. At a vertex let $A$
be the basis path through it, empty at the dummy root. The pieces
are each child subtree and each individual nonbasis label assigned
at this vertex. For a union $B$ of any such pieces and
$C=E\sm(A\cup B)$ we have
\begin{equation}\label{eq:guide}
                  M/A=(M/A)\res B\ \oplus\ (M/A)\res C .
\end{equation}
Indeed both $A\cup B$ and $A\cup C$ are spanned by the basis
labels they contain, by the chain property and the placement.
Thus this separation still holds with arbitrary surviving subsets
on the two sides.

Process vertices in postorder. Start at a vertex with $A$ and
add its pieces one at a time using only survivors from each child.
After each addition solve at $h,k$ on the current local restriction.
On success choose one returned maximum as $q_0$ in
Lemma~\ref{lem:move}, protect $A$ and record the deletion data
for restoration. Pass to the parent the
survivors other than strict ancestors. A basis vertex with no
additions passes itself, and a bare path here is just a free
restriction, feasible at $h\ge1$. Solve the final restriction at
the dummy root. A failed local solve is on a restriction of the
original input. To extract a minor, try deleting and contracting
each remaining label, keeping an operation whenever failure persists.
A skipped operation cannot become possible later by minor
monotonicity and commutation on distinct labels. One pass suffices.

On success all labels still present outside each local reduction
constitute an allowed outside set by \eqref{eq:guide}. Reverse the
deletions conceptually in their exact reverse order. Part (i) of
Theorem~\ref{thm:restriction} implies that the final set witnesses
the full optimum loss. Repeat the pass from the original input with
the same forest, additionally protecting every locally present
member of that witness. At each deletion the protection and the
outside together contain the witness. By minor monotonicity the
minimum loss is the same on every intermediate restriction, so
part (ii) applies at every step. On the second final set compute the maxima and
their tests, and lift the trees \emph{of every maximum} in reverse
order. The transferred tests and the full tree formulas
\eqref{eq:postorder} are the promised outputs. There is no search
over the ways a visible maximum might extend.

\begin{proof}[Resource bounds in Theorem~\ref{thm:oracle}]
There are at most $n$ additions per pass, one per child or
nonbasis label, and one final solve even for empty input. The path size is at most
$K^2$ and the first final set satisfies \eqref{eq:coresize} with
$A=\varnothing$. Thus even on the second pass every local input
has $m\le2^{O(H+1)}$ labels, also $m\le(H+2)^{O(h+1)}$ if
representable. Indeed one combines at most two compressed sets
and the protected labels, or adds a single label. The bounds hold
also for a first failing merge since its preceding pieces succeeded.
There are polynomially many local solves per merge, including
private depth computations, repeated deletions and extraction of
a minor upon failure. Use Theorem~\ref{thm:length} and the table
at each deletion in Appendix~\ref{sec:restorecost}. No new queries
are needed per maximum during restoration. Minor queries have
polynomial local overhead, by adjoining a basis of the contracted
set to each independence test. The table and local
polynomial costs $(m+1)^{O(H+1)}$ give $2^{O((H+1)^2)}$
in general and $2^{O((H+1)(h+1)\log_2(H+2))}$ on representable
inputs, within the respective time bounds. The rank-query
support cost $O(K^3(n+1))$ is absorbed by the first query term.

\step{The sharper bound at height one}
Keep the forest, both passes and failure extraction. For a local
matroid $P$ on $U$ put $m=|U|$. Run the companion solver
\cite[Theorem~11, pp.~12--13]{Packing} on $N=P^*$ at budget $k$.
By $r_N(X)=|X|-r_P(U)+r_P(U\sm X)$, greedy ranks cost $O(m+1)$
queries to $P$ per independence test in $N$. Its deficit is $a_1(P)$
by Section~\ref{sec:stars}. In $2^{O(k\log_2(k+2))}(m+1)^{O(1)}$
time the solver reports $a_1(P)>k$ or returns $a_1(P)$, a maximum
packing of $N$ and the \emph{full} labelled list $\PP_1(P)$ on $U$.
The list has at most $(3k+1)^{3k}2^k$ entries, one on success at $k=0$.

The solver's one-copy reduction deletes from $N$ the union $W$ of
$o$ disjoint fundamental circuits forced as classes in every optimum.
This contracts $W$ in $P$. Removing the classes is an order
isomorphism on \emph{all} optima \cite[Proposition~6(ii)]{Packing}.
With $k$ capped locally at $r_P(U)$, the residual dual rank is
$r_0=r_P(U)-r_P(W)$ and the budget is $k-s$ for the joint excess
$s=r_P(W)-o$.

At the largest residual class count $t$, the solver restores all
$o$ classes on their original labels to \emph{each} distinct maximal
family. The canonical stars have $t+o$ nonroot leaves and loss
\[
                r_P(U)-(t+o)=s+r_0-t.
\]
Unused labels go at the root, the only vertex if $t+o=0$.
Even at $k=0$ many classes may be restored. The solver shrinks
only a copy of one family for the packing.

For matrices over a fixed finite field, \cite[Theorem~2]{Packing}
counts maximum packings. In $N=U_{1,5}$ there are $15$ (two pairs)
but only $10$ maximal optima (a pair and a triple). Families maximal
among those of loss at most $k$ \cite[\S6.1, Proposition~12]{Packing}
can be suboptimal.

For the tests, normalize each star by the stopping and direct-sum
rules of Section~\ref{sec:split}. At a remaining connected node
split off a whole class. The projected connectivity is zero and
both private stars fit, so Theorem~\ref{thm:split} applies.
Construct the tests of Theorem~\ref{thm:tests} with local ranks.
For private depth searches in Appendix~\ref{sec:move}, test rank
zero first. Depth at most one is then equivalent to independence
of one representative of each nonloop parallel class.

Here $H=k+1$ and $m\le2^{O(H+1)}$ even at the first failure.
We can afford polynomially many local queries per maximum in
restoration as well. As in \cite[\S7.6]{Oracle}, the distinct branch
traces on the local labels form a laminar family of size $O(m+1)$. Adjoin the
whole set and singletons and count the nonunary inclusion tree,
allowing one empty trace separately. Cache the local ranks for
cuts and erasure demands by trace and component or group. At each
level the decreasing closed sets $\mathcal F_v$ have at most $H+1$
values by integral excess drops, so choosing reserves also fits.
Paths, branch sizes and multiplicities still use the actual tree
positions, with no further queries. Including the layer searches
and all answers costs $2^{O(k\log_2(k+2))}$ queries per addition
and final solve, with polynomial time overhead in $n+1$.
Add the initial support cost separately. With rank access
$O(K^3(n+1))$ fits the first term even here.
\end{proof}

\roomfor{9}
\subheading{All extensions, including their full profiles}
\begin{corollary}\label{cor:all}
For depth $d$ the canonical list of all maximal progressive
extensions, the tests of Theorem~\ref{thm:one}, their common
trees and the full component sets in \eqref{eq:blocks} are
computable in time $2^{O(2^d)}(n+1)^{O(1)}$ with
\[
            2^{O((d+1)^2)}(n+1)+O(2^d(n+1)\log_2(n+2))
\]
independence queries, or just the first term with rank access.
The test labels together number at most $2^{O(d+1)}$.
\end{corollary}
\begin{proof}
Find $d$ by successive zero-loss thresholds, summing the support
costs geometrically. Return the empty list at $d=0$ or if the
call at $h=d-1,k=1$ fails. For $h=0$ success means rank one and
is immediate. At $h=1$ one may use the general table algorithm.
Theorem~\ref{thm:restriction} and profile preservation give the
claims except for producing the component sets without asking
fresh questions about the full matroid for each maximum.

The final restriction $Z$ has depth $d$ since its loss at $d-1$
is one. Extend its basis $D$ to a
basis $D\cup B$ of $M$. For one maximum let $q_0,q$ be its visible
and full profiles. Every hyperplane of $q$ is a hyperplane of
$M$. Indeed it contains all labels outside one positive-rank
component, on whose exterior $r-q$ is already maximal by
\eqref{eq:profile}. Thus the rank deficit of one and every
increment above that hyperplane agree in $M$. This applies also to
$q_0$ in $M\res Z$ because Section~\ref{sec:transport} proves that
the trace is itself a profile. Keeping just the full profile loss
would be insufficient. In Example~\ref{ex:triangles}, restrict the
profile to $\{x,u+x,y\}$. It still loses one rank and has hyperplane
$\{y\}$, which is no hyperplane of the free restriction of $M$.

Take a basis $J\subseteq D$ of $q_0$, possible by the quotient
property. Since the full profile loss is attained on $Z$,
$J\cup B$ is a basis of $q$. We want its fundamental graph.
The fundamental hyperplane omitting $b\in B$ contains
$D\cup(B\sm\{b\})$ since $J$ spans $Z$ in $q$. Hence these
incidences are the original ones at $D\cup B$, learned once
by the support procedure. For $j\in J$ the trace on $Z$ of the
fundamental hyperplane is $H_j=\cl_{q_0}(J\sm\{j\})$ since $B$
is independent over $Z$. Compute it by summing the private ranks
at the visible maximal tight branches on $J\sm\{j\}$ plus one
trial label, using the local table. Extend $D\cap H_j$ to a basis $P$ of $H_j$
in $M\res Z$. It needs at most $g\le d$ labels outside $D$,
since $|P|=|D|-1$ and $J\sm\{j\}\subseteq H_j$. The set $P\cup B$
spans the full hyperplane in $M$, by containment and rank. For
each $e\notin Z\cup B$ its incidence with $j$ is exactly independence
of $P\cup B\cup\{e\}$. Prepare these tests for \emph{all} sets
$P$ of the stated form by removing $i+1$ labels of $D$ and
inserting $i$ from $Z\sm D$, $0\le i\le d$. There are
$(|Z|+1)^{O(d+1)}(n+1)=2^{O((d+1)^2)}(n+1)$ queries in total.
Keep the graph components meeting the basis. They give the full
blocks in \eqref{eq:blocks}. Each block carries the corresponding
private rank of $M$, so this also outputs the profile formula.
\end{proof}

The time for a list is consistent with the lower bound of
Proposition~\ref{prop:many}. A method for producing a single tree
can discard distinct choices leading to different maxima. The
one-witness acceleration in \cite[Appendix~A]{Oracle} is not used
here. With a matrix, each test in Theorem~\ref{thm:one} asks for
membership in a column span. Intersect these spans by elimination
to obtain the actual vector spaces, with polynomial work per test
in the field-operation model and polynomial bit cost over $\Q$.

\appendix
\heading{Restoring a partial tree after a deletion}\label{sec:move}

We prove Lemma~\ref{lem:move} in full, adapting the hierarchy,
ordered selection and rule for moving a group from
\cite[\S\S3, 4 and~7]{Oracle}. Here the hierarchy starts
in a quotient. The tree to be restored
may have fewer edges than its rank, and all estimates must imply
\eqref{eq:move}, even for a quotient we are not given.

Here is the plan. We decide which label $x$ to delete before we
know the tree on the surviving labels. For restoration we take a
group $G$ containing $x$, detach all its old labels and give it a
fresh tree. This requires erasing a prescribed number of old edges.
We first bound this number branch by branch. If no single component
along a hierarchy path can be put back easily, each failure produces
many other components whose contributions compete for the same
few edges. Counting them simultaneously gives a second bound on
the erasures. We use the better bound separately in each branch.

\subheading{Components and ordered selection}
For $C\subseteq Z$ one has
\begin{equation}\label{eq:budget}
          \beta_M(C)\le\beta_M(Z)+\beta_{M_Z}(C).
\end{equation}
Indeed $r(C)-r_Z(C)$ is at most its value $\beta_M(Z)$ on $Z$.
Thus passing to a union of private components costs no increase,
and following one side of a split costs at most its connectivity
in the current private matroid.

Suppose $C$ ranges over components of $M_Z$, with private ranks
$\alpha_C=\nu_M(C)$ and depths $\delta(M_C)$. Write $\bigcup J$ for the
union of a collection $J$ of components. Put
\[
          \rho(J)=r(\bigcup J)-\sum_{C\in J}\alpha_C .
\]
This is nondecreasing and submodular, vanishes at the empty set
and has total value $\beta_M(Z)$. Indeed it is the rank lost on
contracting $\bar Z$ for unions of components. Use closure for
$\rho$, adjoining everything that does not increase its value.
Diminishing returns makes this a closure operator. If
$C\in\cl(J)\sm J$, then
\begin{equation}\label{eq:absorb}
 r(Y\cup C)-r(Y)=\alpha_C
 \quad\text{whenever }\bigcup J\subseteq Y\subseteq E\sm C ,
\end{equation}
since both extreme conditioning sets give this gain.

\step{One layer}
From any list of components of equal positive boundary
$\beta_M(C)=a_0$, process in decreasing order of private depth,
breaking ties arbitrarily. Keep a component if two closed sets
missing it can cover all earlier kept components. If two closed
sets miss $C$, either $C$ was kept or they miss an earlier kept
component too. Thus the layer contains a component missed by both
of depth at least $\delta(M_C)$. Search for a witnessing pair by
starting with two empty collections, adding an uncovered
earlier component to one or the other, branching, and closing after
each addition. Stop a branch when the component to be missed belongs
to either closure. A valid pair can be followed and each addition
raises the sum of the two values of $\rho$, at most $2\beta_M(Z)$.
This is the ordered selection of \cite[Lemma~3.1]{Oracle}. Compare
\cite[Lemma~5]{KNS} on two hyperplanes and
\cite[Proposition~3.1]{KO} on covering by flats.

For every nonempty sublist $J$ of the layer, its last acceptance has
two witnessing sets. The earlier members they cover inside $J$
have excess at most $\rho(J)-1$ on each side. Every nonempty
sublist has excess at least $a_0$. Induction therefore bounds the
layer size by $2^{\beta_M(Z)-a_0+1}-1$.

For a representation, another bound is $\binom{\beta_M(Z)+1}{2}$.
In the space $\spn Z\cap\spn\bar Z$ associate to $C$ the subspace
$\spn C\cap\spn\bar Z$. For any $J$ these subspaces span a space of
dimension $\rho(J)$, since the images of the components modulo
$\spn\bar Z$ are independent as subspaces. At each acceptance
the two witnessing spans cut out proper subspaces of the new one.
Choose a vector outside both. If nested, avoid the larger. Otherwise
sum a vector from each of the two set differences. For each span
choose a linear form vanishing on it and nonzero on this vector.
Their product vanishes on every earlier choice and detects this one.
Triangular evaluation makes these products independent in the space
of homogeneous quadratics, of dimension $\binom{\beta_M(Z)+1}{2}$ over any field
\cite[Theorem~1]{DF}. Compare \cite[Lemma~3]{Wahlstrom} and the
column sampling in \cite[\S5.1]{Packing}. Here selection needs
no representation.

Repeat on the remaining list until all components are in layers,
always using closure on all components of the side. At boundary
zero use singleton layers in decreasing order of depth. The positive
boundary rule always accepts the first remaining member.

\subheading{Choosing the label to delete}
Let $q_0$ be the given local quotient. Protect, in addition to $A$,
the noncoloops $S$ of $q_0$ on one basis of $M$. They number at
most $k2^h$ by Lemma~\ref{lem:cyclic} and witness its full loss,
since removing the coloops preserves nullity. After each deletion
outside $A\cup S$ restrict both ranks. The quotient has depth at
most $h$ and still has its full loss on $S$. This extra protection
is internal to the construction. We impose no condition on the
ambient rank or the visible quotient at $S$.

Construct a hierarchy in $q_0$ with initial side $E$ and budget
$h$. At a side separate the components of its private matroid,
marking those meeting $A\cup S$. Each component is either a
singleton or is split by Lemma~\ref{lem:ordinary} from an optimal
private tree. For a component of private depth $d_i$ and split cost
$k_i\ge1$, the two new sides have budget $d_i-k_i$. At a side of
budget $h_i$ take the union $Z_i$ of the unmarked components.
Its exterior includes $S$, so
\begin{equation}\label{eq:unmarked}
         (q_0)_{Z_i}=M_{Z_i},\qquad
 \beta_M(Z_i)\le\beta_{q_0}(Z_i)+k\le H-h_i .
\end{equation}
The first inequality follows by expanding the two connectivities,
and the second by \eqref{eq:budget} in $q_0$ along the hierarchy.
All later private matroids below this union thus agree with those
in $M$. Form layers in $M$ for the components at $Z_i$, separately
by boundary.

For an unprotected label $x$ start at the first side where its
component is unmarked. Index this suffix of sides along its path
by $1,\ldots,l$, and call the component containing $x$ at $Z_i$
by the name $D_i$. Thus $D_l=\{x\}$. Write
\[
 \begin{array}{lll}
 b_i=\beta_M(Z_i), & a_i=\beta_M(D_i), & c_i=b_i-a_i,\\
 d_i=\delta(M_{D_i}), & R_i=b_i+h_i, & \Phi_i=2R_i+h_i .
 \end{array}
\]
For $i<l$, $h_{i+1}=d_i-k_i$ and $b_{i+1}\le a_i+k_i$.
Thus $R_{i+1}\le a_i+d_i$, and
\begin{equation}\label{eq:budgetsum}
        l\le h+1,\qquad R_1\le H,\qquad
             \sum_i(c_i+h_i-d_i)\le H .
\end{equation}
Let $\ell_i$ count the layers before $D_i$ in its boundary class,
and set
\[
            u_i=\left\lceil\frac{\ell_i}{c_i+1}\right\rceil,\qquad
            \gamma_i=(u_i-c_i-(h_i-d_i)-2)_+ ,
\]
where $z_+=\max(z,0)$. We seek a label with $\sum_i\gamma_i>5H$.

If there is none, the required size bounds already hold.
Indeed $\sum_i u_i\le8H+2$ by \eqref{eq:budgetsum}. After choosing
a starting side, encode the $c_i,u_i$ in unary with terminators,
the offset $(c_i+1)u_i-\ell_i$ in $c_i$ bits, the index within
the layer in $c_i+1$ bits and the next side by one bit. This works
since $c_i+1\le2^{c_i}$ and the layer bound applies. From the current
side $b_i$ is known, so the class and its member are determined.
This uses $O(H+1)$ bits in all. There are at most
$1+2h|A\cup S|$ starting sides, since each marked component that
splits can be charged to a protected label below it at most once
per level. Include the protected labels themselves to obtain the
first bound in \eqref{eq:coresize}. In the representable case
each $\ell_i=O((H+1)^2)$, each layer has size $O((H+1)^2)$ and
there are at most $H+1$ classes. Thus every side has only
$(H+2)^{O(1)}$ choices of an unmarked component. There are at
most $h+1$ levels. Counting again from the starting sides gives the
second bound, absorbing $1+k2^h$. This stopping rule works without
knowing representability.

Otherwise fix such an $x$. There is a start $s$ with $\gamma_s>0$
and
\begin{equation}\label{eq:advance}
 \sum_{i\ge s}\gamma_i>\Phi_s,\qquad
 \sum_{i=s}^{j-1}\gamma_i\ge\Phi_s-\Phi_j+2c_j
                                       \quad(s<j\le l).
\end{equation}
Set $\Phi_{l+1}=c_{l+1}=0$ and start just after the last minimum
of the partial sums of $\gamma_i-(\Phi_i-\Phi_{i+1}+2c_{i+1})$,
including the initial zero. Their total is positive by
\eqref{eq:budgetsum}. Every nonempty prefix from this start
has positive sum, which proves the assertions.
Only indices $i\ge s$ with $\gamma_i>0$ will be called active.

\subheading{What an attachment requires}
Now let $T$ be the visible partial tree for $p$ in
Lemma~\ref{lem:move}. Write $[v]$ for the path to $v$, $X_y,m_y$
for a branch of $T$, and $Y_y=V\sm X_y$, $Y=Y_y\cap E$. At the
root set $X_{\rm root}=V$. For a proposed group $x\in G\subseteq
E\sm A$ write
\[
 F=E\sm G,\quad P=M_G,\quad
 \alpha=r_P(G),\quad \alpha'=r_P(G^-),\quad b=\beta_M(G).
\]
We have $\Delta=\alpha-\alpha'$ since $\widehat M/(F\cup Q)=P$.
Also $p/(F\cup Q)=P\res G^-$ by the full-loss hypothesis in the
lemma. Suppose a full tree for $P$ of height $h_*\le\min(h,t)$ is available.
Detach the labels of $G^-$, contract $\alpha'$ old tree edges and
attach the tree for $P$ at the image of $u\in T$. This gives the
correct edge count. If there are fewer than $\alpha'$ old edges,
erase all of them and use just $|E(T)|+\Delta$ edges of the private
tree at the root, contracting the others. For every fresh edge the
exterior contains $F\cup Q$, so \eqref{eq:move} reduces to the
private capacity test.

If $e_y$ old edges are erased in the branch of a surviving edge
$y$, its new exterior and size are
\[
\begin{array}{c|cc}
 & D & m'\\ \hline
 y\in[u]     &Y_y\sm G  &m_y-e_y+\alpha\\
 y\notin[u]  &Y_y\cup G &m_y-e_y .
\end{array}
\]
Indeed contracting other edges preserves the side of every unmoved
label and of $u$. Write $B(D)$ for the right side of
\eqref{eq:move}. A surviving edge requires
$e_y\ge\eta_y:=m_y+\alpha\mathbf1_{\{y\in[u]\}}-B(D)$.
For local $C$ let $\kappa_y(C)$ be the connectivity across
$C,E\sm C$ after contracting $Y$, retaining contracted labels as
loops. In particular
\[
 \kappa_y(G)=r(Y\cup G)-r(Y)-\alpha+r_P(Y\cap G).
\]
A sufficient number of erasures in the branch of $y$ is
\begin{equation}\label{eq:d0}
 d_y^0=\nu_{P\res G^-}(X_y\cap G^-)+
                         \mathbf1_{\{y\notin[u]\}}\kappa_y(G).
\end{equation}
Erasing the entire branch always suffices for its own test. To check
\eqref{eq:d0}, the old bound is $m_y\le p(V)-p(Y_y)$.
On $[u]$ the exterior drops in $p$-rank by at least
$r_P(Y\cap G)$ by contraction of $F\cup Q$. Off $[u]$ the new
exterior is $D=Y_y\cup G$. Its increase for purposes of
\eqref{eq:move} is bounded by
\begin{equation}\label{eq:gain}
 p(D^-)-p(Y_y)+\hat r(D)-\hat r(D^-)
 \le\hat r(D)-\hat r(Y_y)\le r(Y\cup G)-r(Y).
\end{equation}
Here the last step uses \eqref{eq:localgain}. Subtracting $\Delta$
gives the off-path bound in \eqref{eq:d0}.

\step{Testing erasure demands}
Write $t_0=t-h_*$. Force erasure of all edges on $[u]$ beyond
depth $t_0$. These conditions ensure the height bound. For integer demands
$0\le d_y\le m_y$ in the respective branches, exactly $\alpha'$
erasures are possible, assuming $|E(T)|\ge\alpha'$, if and only if
every antichain $\mathcal W$ satisfies
\begin{equation}\label{eq:antipay}
 \sum_{y\in\mathcal W}d_y+
 \begin{cases}
  (\dep_T(y)-1-t_0)_+ & y\in\mathcal W\cap[u],\\
  (\dep_T(u)-t_0)_+ & \mathcal W\cap[u]=\varnothing
 \end{cases}
 \ \le\alpha'.
\end{equation}
Indeed the second term counts forced erasures outside the antichain
branches. Conversely, if $f_y$ are forced inside a branch, the
minimum further erasures there equal
$\max(0,d_y-f_y,\sum_z e_z)$ where $e_z$ are the corresponding
minima at its children. After meeting child minima one can pad
to the required number. Expanding this recursion over antichains
and adding back all forced erasures gives exactly the maximum left
side of \eqref{eq:antipay}, including the empty antichain. Pad to
$\alpha'$ as needed. Thus we also have a polynomial construction.

\subheading{What prevents a single component from working?}
At active level $i$ consider the components of $M_{Z_i}$, with
the closure for that side. For each old edge let
\[
                     A_y=\{C:\kappa_y(C)=0\}.
\]
These sets increase down the tree, since contraction can only
decrease a cut value. They are closed for $\rho$. Indeed in
$M/Y$ the members of $A_y$ separate as summands, so their union
$J$ does too. If $C\notin A_y$, its connectivity after contracting
$J$ alone is at least its positive connectivity after also contracting
$Y$. The former equals $r(J\cup C)-r(J)-\alpha_C$, proving closedness.
The connectivity vanishes also on any union of members of $A_y$.

At each active level, $d_i\le t$ and every component other than
$D_i$ at that side has private depth at most $t$. This is immediate
if $t\ge h$. Otherwise $T$ is full for $p$. Contract the visible
exterior of $Z_i$, which contains $A\cup Q$. Compatibility and the
full-loss hypothesis give $M_{Z_i}\res Z_i^-$, in which only the
summand on $D_i$ has lost a label. The other components are therefore
minors of $p$. One of them has depth at least $d_i$. Indeed there
is an earlier layer by $\gamma_i>0$. Use two copies of the closure
of the empty collection in the selection rule if $a_i>0$, and depth
order otherwise.

Call $y$ required if $D_i\notin A_y$. If all required edges lie
on a path of length at most $t-d_i$, move just $D_i$ to its end
(or the root for the empty path). Take $d_y=\min\{m_y,d_y^0\}$.
There are no forced erasures and the off-path surcharge in
\eqref{eq:d0} vanishes. Superadditivity of private capacities
gives \eqref{eq:antipay}. This includes the case $a_i=0$.
Assume henceforth that this fails for every active $i$.

Follow the required edges, closed under ancestry, to the first
fork or to depth $t-d_i$, whichever comes first. Before the limit
choose two required children $w,w'$ at the fork. At the limit choose
one required child twice. Such a child then has depth $t-d_i+1\le t$,
so $d_i>0$. Each earlier layer in the class of $D_i$ supplies a
component of depth at least $d_i$ outside $A_w\cup A_{w'}$.
It meets both branches, since a fully visible component missing
a branch has connectivity zero there. At a fork this gives at least
two labels and thus positive private rank. At the limit positive
depth gives positive rank. Figure~\ref{fig:obstructions} shows
the two possibilities.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 req/.style={line width=1.1pt,draw=copper,line cap=round},
 off/.style={line width=.62pt,draw=navy!60},
 desc/.style={font=\footnotesize,align=center}]
 \draw[teal,densely dashed] (-1.6,.44)--(10.1,.44)
         node[right,font=\footnotesize,align=left]{depth\\$t-d_i$};
 \begin{scope}
  \draw[off] (0,1.75)--(-.64,1.12)--(-1,.46)
             (-.64,1.12)--(-.4,.5) (0,1.1)--(.83,.46)
             (0,.45)--(-.36,-.15) (0,.45)--(.46,-.15);
  \draw[req] (0,1.75)--(0,.45);
  \node[vertex] at (0,1.1){};
  \node[vertex,label={[fill=white,inner sep=1.5pt]right:$u$}] at (0,.45){};
  \node[origin] at (0,1.75){};
  \node[desc] at (0,-.74){Attach at $u$};
 \end{scope}
 \begin{scope}[xshift=4.24cm]
  \draw[off] (0,1.75)--(1.09,1.16) (-.54,.44)--(-1.02,-.15)
        (-.54,.44)--(-.23,-.15) (.54,.44)--(.22,-.15) (.54,.44)--(1.12,-.15);
  \draw[req] (0,1.75)--(0,1.1)--(-.54,.44) (0,1.1)--(.54,.44);
  \node[origin] at (0,1.75){};
  \node[vertex] at (0,1.1){};
  \node[vertex,label={[fill=white,inner sep=1.5pt]left:$w$}] at (-.54,.44){};
  \node[vertex,label={[fill=white,inner sep=1.5pt]right:$w'$}] at (.54,.44){};
  \node[desc] at (0,-.74){A fork above the limit};
 \end{scope}
 \begin{scope}[xshift=8.48cm]
  \draw[off] (0,1.75)--(-.87,1.1)--(-1.16,.44)
               (-.87,1.1)--(-.57,.44) (0,1.1)--(.86,.44);
  \draw[req] (0,1.75)--(0,-.15);
  \node[origin] at (0,1.75){};
  \node[vertex] at (0,1.1){};
  \node[vertex] at (0,.44){};
  \node[vertex,label=right:{$w=w'$}] at (0,-.15){};
  \node[desc] at (0,-.74){A required edge below the limit};
 \end{scope}
\end{tikzpicture}
\caption{The thick edges are required by $D_i$. On the left
a single attachment covers them. In the other two cases the closed
sets at $w,w'$ select components whose first marked edges must
compete for positions on a short path.}
\label{fig:obstructions}
\end{figure}

\step{Keeping a spanning collection}
Shorten the followed path, if necessary, to depth $(t-h_i)_+$.
At a position $v$ on this shortened path set
\[
      \mathcal F_v=\bigcap_{y\text{ incomparable to }v} A_y ,
\]
using all components for the empty intersection. These closed sets
decrease and contain $D_i$, since any incomparable required edge
would have forced an earlier fork. There are at most $c_i+1$
distinct sets. A strict drop lowers $\rho$ by at least one, from
at most $b_i$ to at least $a_i$.

Let $\mathcal H$ be all components of private depth at least $d_i$
in the earlier layers of this class. Call $v$ good if
$\mathcal H\cap\mathcal F_v$ spans $D_i$ for $\rho$. The root is
good. Otherwise two copies of $\cl(\mathcal H)$ missing $D_i$
would force each earlier layer to supply a member of $\mathcal H$
outside its closure. There is at least one earlier layer by
$\gamma_i>0$.

If every position is good, use the choices outside
$A_w\cup A_{w'}$ above. Otherwise at the first bad position $z$
replace the two closed sets by $A_w$ and
$\cl(\mathcal H\cap\mathcal F_z)$. Both miss $D_i$.
The resulting choice from each earlier layer meets $X_w$ and
lies outside $\mathcal F_z$. It therefore also meets a branch
incomparable to $z$, hence disjoint from $X_w$ as $w$ is strictly
below $z$. Again each choice has positive private rank.

Assign each choice $C$ to the last position $v$ on the shortened
path with $C\subseteq X_v$, allowing the root. Then
$C\in\mathcal F_v$ since it misses incomparable branches. All these
positions are good, since in the modified case they precede $z$.
Group the choices by the value of $\mathcal F_v$. A largest group
has at least $u_i$ members. Let $v_i$ be its deepest assigned
position and $L_i$ a member assigned there. Thus
$L_i\subseteq X_{v_i}$. Starting with $L_i$, greedily select from
$\mathcal H\cap\mathcal F_{v_i}$ a collection $\mathcal R_i$
spanning that entire collection. At most $c_i+1$ members are needed
since the first has excess $a_i$. This reserve spans both $D_i$
and the chosen group. Denote the members of the group outside the
reserve by $\mathcal I_i$, so
\begin{equation}\label{eq:saving}
             |\mathcal I_i|-(h_i-d_i+1)\ge\gamma_i .
\end{equation}

\roomfor{8}
\subheading{One assignment of edges for all levels}
Take the group at level $s$, pool the counted components over
all active levels and write $K$ here for the remainder of $G$.
\[
 G=D_s\cup\bigcup\mathcal R_s\cup\bigcup\mathcal I_s,\quad
 \mathcal I=\bigcup_{i\ {\rm active}}\mathcal I_i,\quad
 K=G\sm\bigcup\mathcal I,\quad \alpha_*=\sum_{C\in\mathcal I}\alpha_C.
\]
The components used at level $s$ are summands of $P=M_G$, so
$h_*\le\min(h_s,t)$ and $\dep_T(v_s)\le (t-h_s)_+\le t_0$. They all belong
to $\mathcal F_{v_s}$. In particular
\begin{equation}\label{eq:safe}
 b\le b_s,\qquad
 \kappa_y(G)=0\quad\text{for }y\text{ incomparable to }v_s .
\end{equation}
At each level the chosen components are disjoint from $D_i$,
which contains all later choices. Thus the counted components in
$\mathcal I$ are disjoint and every reserve lies in $K^-$.

For $Z\subseteq G$ write $g(Z)=r(Z)-r_P(Z)$, nondecreasing with
maximum $b$. Each counted $C$ gains $\alpha_C$ over any superset of
$K^-$ avoiding $C$, by its reserve and \eqref{eq:absorb}. This
holds also in $P$, giving
\begin{equation}\label{eq:rankpooled}
 r(G)=r(K)+\alpha_*,\qquad \alpha=r_P(K)+\alpha_*,\qquad
                  \alpha'=r_P(K^-)+\alpha_* .
\end{equation}
The reserve at $s$ spans all components forming $G$ at that level.
Its excess therefore equals $b$ and is the value of $g$ on its
union. Consequently
\begin{equation}\label{eq:reserve}
 g(K^-)=g(K)=b,\qquad r(K)-r(K^-)=\Delta,\qquad
 g(L_j)\ge b-\sigma_j,\quad \sigma_j=R_s-R_j+c_j
\end{equation}
for every active $j$. For the last bound start at the direct
summand $D_s$ in $P$. All private ranks below it are unchanged.
By \eqref{eq:budget} in $P$, $\beta_P(L_j)\le\sum_{i=s}^{j-1}k_i
\le h_s-h_j$, also for $j=s$ since $L_s$ is a summand. Hence
$g(L_j)=a_j-\beta_P(L_j)\ge b_s-\sigma_j$.

\step{Marking edges}
For marking only, put $B=(F\cup Q)\cup K^-$ and
$p^\circ=(p\res B)\oplus(p/B)$. The contraction $p/B$ is the direct
sum of the private matroids of \emph{all} $C\in\mathcal I$.
Indeed contracting $F\cup Q$ gives $P\res G^-$, and the private
gains above give additivity after contracting $K^-$. Agreement of
gains on $C$ implies agreement on its subsets by diminishing returns.
Also $p^\circ\le p$ with $p^\circ(V)=p(V)$, so capacities can only
increase and $T$ remains partial. No quotient relation is needed here.

In $p^\circ$ process edges in postorder. At each edge choose
a pivot outside the closure of its exterior and previous pivots.
Only the $m_y-1$ proper descendants can have previous pivots inside
$X_y$, so \eqref{eq:capacity} allows the choice. All branch pivots
are independent over that branch's exterior, since their own
exteriors contain it. Mark each edge by its pivot's summand.
The number of marks of any one summand in a branch is bounded
by its capacity on the branch labels. Contracting all other edges
and erasing all other labels therefore leaves a partial tree for
that summand. This is the partial-tree version of
\cite[Lemmas~2.3--2.4]{Oracle}.

A counted $C$ receives at most $\alpha_C$ marks. If it receives exactly
$\alpha_C$, the projected tree is full. As $M_C$ is connected of positive
rank, it has one first edge, on every path to $C$, whose lower
endpoint has old depth at most $t-\delta(M_C)+1$. Indeed all its
marks lie below or at that edge. If it receives fewer marks,
every branch already contains at most $\alpha_C-1$ of them.

\step{Bounding the marks without finding them}
For $C\in\mathcal I_i$ receiving all its marks, the first lies on
$[w]$ at this level. At a fork the two branches it meets force the
common prefix, and at a depth limit use $\delta(M_C)\ge d_i$.
For a modified choice it meets both $X_w$ and a branch incomparable
to $z$, forcing the common prefix above $z$. In fact all such first
marks lie on $[v_i]$ extended towards $w$ by at most $h_i-d_i+1$
edges. For an endpoint on the shortened path the assigned position
of $C$ is at least that deep. For an endpoint beyond the shortened
path all of $C$ is below its end, so both the assigned position and
$v_i$ equal that end. Its distance to $w$ is at most $h_i-d_i+1$.

Let $s_{iy}$ count the edges of this extended path in the branch
of $y$. Write $\nu_C(S)=\nu_{M_C}(S\cap C)$ and
$\nu_C^\circ=\min(\nu_C,\alpha_C-1)$. Define
\[
 \pi_{iy}=\min\left\{\sum_{C\in\mathcal I_i}\nu_C(X_y),\
                 s_{iy}+\sum_{C\in\mathcal I_i}\nu_C^\circ(X_y)\right\},
 \qquad \pi_y=\sum_{i\ {\rm active}}\pi_{iy}.
\]
The preceding argument proves both bounds on marks used in the
minimum, since first marks are distinct. The capped capacity is
superadditive on disjoint sets. If both sets meet $C$, the uncapped
sum is at most $\alpha_C-1$ by connectedness, since equality to $\alpha_C$
would separate the first part from its complement. If one misses
$C$ use monotonicity. Thus for every antichain $\mathcal W$,
\begin{equation}\label{eq:marksum}
 \sum_{y\in\mathcal W}\pi_{iy}\le
       \sum_{C\in\mathcal I_i}\alpha_C-
         \mathbf1_{\{\mathcal W\cap[v_i]=\varnothing\}}\gamma_i .
\end{equation}
Indeed the first bound gives the total private rank. When the
antichain misses $[v_i]$, at most $h_i-d_i+1$ slots of the extended
path occur in its branches, so the second bound saves at least
$\gamma_i$ by \eqref{eq:saving}.

\step{A second sufficient demand}
Set $P'=P\res K^-$, $R'=M\res K^-$, intersecting capacity arguments
with $K^-$ below. We may take
\begin{equation}\label{eq:d1}
 d_y=\min\{m_y,d_y^0,d_y^1\},\qquad
 d_y^1=\pi_y+
 \begin{cases}
          \nu_{P'}(X_y)&y\in[u],\\
          \nu_{R'}(X_y)&y\notin[u].
 \end{cases}
\end{equation}
For the shortfall $\eta_y$ we use the original quotient $p$. Put
$Y'=Y_y\sm\bigcup\mathcal I\subseteq B$. The summand $p\res B$
supplies at least $m_y-\pi_y$ marks in the branch, so
\[
        m_y-\pi_y\le p(B)-p(Y')=p(V)-\alpha_*-p(Y').
\]
On $[u]$ the rank drop from $Y'$ to $Y_y\sm G$ is at least
$r_P(Y\cap K)$ by contracting $F\cup Q$. Off $[u]$ apply
\eqref{eq:gain} starting at $Y'$. Adding $G$ locally costs at
most $r(K)-r(Y\cap K)+\alpha_*$ by first adding $K$ and then the
counted components over their reserves. Substituting in $\eta_y$
and using \eqref{eq:rankpooled}--\eqref{eq:reserve} gives
\[
 \eta_y-\pi_y\le
 \begin{cases}
 \alpha'-\alpha_*-r_P(Y\cap K)=\nu_{P'}(X_y)&y\in[u],\\
 r(K)-r(Y\cap K)-\Delta=\nu_{R'}(X_y)&y\notin[u].
 \end{cases}
\]
Both demands bound the same shortfall. The erasures need not
coincide with the marks.

\subheading{Choosing the attachment and completing the proof}
Start at $u=v_s$, visiting later active levels in order. If $v_j$
is an ancestor of $u$ or equals it, stay. If it is strictly below
$u$, extend the path to $v_j$ and set $u=v_j$. Stop at the first
incomparable $v_j$, or after the last active level.

Consider any antichain $\mathcal W$. If it meets $[v_s]$, every
other member is incomparable to $v_s$. Use \eqref{eq:d0} and
\eqref{eq:safe}. Private superadditivity proves \eqref{eq:antipay},
since $\dep_T(v_s)\le t_0$. Otherwise use \eqref{eq:d1} and
\begin{equation}\label{eq:calcR}
      \nu_{R'}(S)=\nu_{P'}(S)+b-g(K^-\sm S)
                              \qquad (S\subseteq K^-)
\end{equation}
from \eqref{eq:reserve}.

If $\mathcal W$ meets $[u]$ at $y$ strictly below $v_s$, let $j$
be the step that first extended the path through $y$. All earlier
active positions lie strictly above $y$, so \eqref{eq:marksum}
saves all earlier active scores from $\alpha_*$. Besides the mark terms
the total demands are at most
\[
 \nu_{P'}(K^-\cap X_y)+\nu_{R'}(K^-\sm X_y)
            \le r_P(K^-)+b-g(K^-\cap X_y)\le r_P(K^-)+\sigma_j ,
\]
by \eqref{eq:calcR}, superadditivity and $L_j\subseteq X_y$.
At most $h_s-h_j$ further forced erasures occur above $y$ since
$\dep_T(v_j)\le(t-h_j)_+$ and $t_0\ge(t-h_s)_+$. The saving covers both charges by
\[
          \sum_{i=s}^{j-1}\gamma_i\ge
         \Phi_s-\Phi_j+2c_j=2\sigma_j+h_s-h_j .
\]
Together with \eqref{eq:rankpooled} this proves \eqref{eq:antipay}.

If $\mathcal W$ misses $[u]$, all positions visited before stopping
lie at or above $u$ and their scores are saved. The nonmark demands
are at most $r_P(K^-)+b$ by superadditivity in $R'$. If the traversal
finished, the saving exceeds $\Phi_s\ge b+h_s$, covering also all
forced erasures. If instead it stopped at an incomparable $v_j$,
write $u=v_i$ for an earlier position. Every branch of the antichain
lies below $u$ or is incomparable to it. Apply \eqref{eq:calcR}
separately to $S=K^-\cap X_u$ and $K^-\sm S$. They contain
$L_i$ and $L_j$ respectively. The nonmark demands are at most
$r_P(K^-)+\sigma_i+\sigma_j$. Forced erasures number at most
$h_s-h_i$, and $\sigma_i\le\sigma_j$ since
$R_i-c_i=a_i+h_i\ge R_{i+1}\ge R_j$. Thus \eqref{eq:advance}
covers all charges using only scores \emph{before} $j$.
This proves \eqref{eq:antipay} in every case.
The erasure construction proves \eqref{eq:move}, completing
Lemma~\ref{lem:move}.

\subheading{Ranks used in the construction}\label{sec:restorecost}
On $m_0$ local labels each hierarchy takes polynomially many private
depth optimizations at budgets at most $h$. The local solver of
Section~\ref{sec:listing} at loss zero suffices, trying successive
height budgets. Save the private trees. The algorithm chooses $q_0$
from the local maxima, so evaluate its ranks by \eqref{eq:postorder}
on the original local input, then restrict and contract as needed.
Each evaluation uses polynomially many local ranks, with no
representability assumption on $q_0$. The additional layer searches take
$2^{O(H)}(m_0+1)^{O(1)}$ time and queries. At most $m_0$ deletions
are made.

At an algorithmic merge the ambient matroid is the current
restriction of the original input, so $\widehat M\res E=M$.
This equality is stronger than compatibility. Here $t=h$ and the
visible tree is partial for $\widehat M\res V$ of loss at most $k$.
Its branch cuts have connectivity at most $H$ by padding
(Section~\ref{sec:table}). Restrict both sides to $E\sm\{x\}$,
which cannot increase local connectivity. We now have cuts in
$M\sm x$. Reinstating $x$ on either side costs at most one, so
the branch and exterior traces have connectivity at most $H+1$ in $M$.

All unions of components of an unmarked side $Z_i$ have connectivity at most $H$
by \eqref{eq:budget} and \eqref{eq:unmarked}. The same bound holds
for $K$. Indeed in $P$ the union of counted components has
connectivity at most the sum of split costs from $D_s$ downward.
To see this induct upwards along the hierarchy path. Adding whole
direct summands and passing to a summand cost nothing. Following a
split backwards costs at most $k_i$ by \eqref{eq:budget}. The sum
is at most $h_s$. Apply symmetry in $P$ and then
$\beta_M(G)\le b_s\le H-h_s$. All ranks in the closure tests,
$\kappa_y$, \eqref{eq:d0} and \eqref{eq:d1} are therefore on
sets of connectivity at most $8(H+1)$. Indeed they use complements,
unions or intersections of a branch trace, a component or group,
the exterior of its private matroid, $K$ and possibly $\{x\}$.
Use symmetry and subadditivity on unions and intersections of the
nonnegative submodular connectivity function. Choices of paths
and erasures use no other ranks. Thus the stored exchange table of
Section~\ref{sec:table} suffices for every tree. All remaining
work is polynomial in the visible and local sizes per lookup.

\heading{Learning supports with rank queries}\label{sec:rank}

We adapt the rank-access argument of \cite[\S9]{Oracle}
with the circuit cutoff $K$ of Lemma~\ref{lem:cyclic}. On a given
basis $D$ it returns all supports or a circuit of size greater than
$K$ in a specified minor, using $O(K^3(n+1))$ rank queries and
polynomial time. Empty row or column sets need no queries.
Otherwise assume $K\ge2$ and cap it at $n+1$.

Regard $D$ as rows and $Y=E\sm D$ as columns, joined by support
incidence. Let $G$ join rows in a common support. A request on
rows $X$ asks, for each of them, whether it meets a given set of
columns $B\subseteq Y$. One query gives the nonnegative normalized
submodular function value
\[
                  f_B(A)=r((D\sm A)\cup B)-|D\sm A|
                         \quad(A\subseteq X).
\]
Its singleton values are the desired bits. At depth one it counts
the parallel classes meeting both $A$ and $B$. This is additive
since each nonloop class has one basis label. Compare the partition
queries in \cite[Lemma~9, Algorithm~4 and Claim~13]{CL}.

For disjoint $U,V$ test $f_B(U)+f_B(V)=f_B(U\cup V)$. Equality passes to subsets
by submodularity. Failure certifies an edge of $G$ crossing the
cut. Indeed if no support crosses, contract $D\sm(U\cup V)$.
Each column of $B$ is spanned by just one side or is a loop.
Ranks add between the sides
since $U\cup V$ is a basis, proving equality.

\step{Additive blocks}
If $f_B$ is additive on a block of $p$ rows, all bits there can be
read in $O(p/\log(2+p))$ queries by classical coin weighing
\cite{Lindstrom,CM}. We use the binary case of Bshouty's Fourier
construction \cite[\S2.2]{Bshouty}.
Choose the least $j\ge1$ with $j2^{j-1}\ge p$. Give each row a
different index $(S,i)$ with $\varnothing\ne S\subseteq[j]$ and
$0\le i<|S|$. Use tests indexed by all binary strings of length $j$.
Include the row when the string restricted to $S$ belongs to a
chosen set of $2^i$ even-parity strings there. Decode the sets
$S$ in decreasing size, subtracting decoded contributions. Sum
the remaining answers with signs given by parity on $S$. Rows
missing a coordinate of $S$ cancel in pairs. Only rows indexed
by $S$ remain, and division by $2^{j-|S|}$ gives the integer
whose bits are their answers at positions $i$. The minimal choice
of $j$ gives the stated bound.

\step{Paying for failed tests once}
On the same $m\ge1$ rows $X$, up to $\lceil\log_2(2+m)\rceil$
successive, possibly adaptive requests cost $O(m+e_G(X))$ rank
queries in total, where $e_G(X)$ counts internal edges.
Take $p$ the largest power of two at most $m^{1/12}$, treating
bounded $m$ individually. Retain a list of forbidden row pairs
throughout the sequence. For each new request start with additive
singleton blocks and double sizes $b=1,2,4,\ldots,p/2$.

At a given size make at most $p$ passes. In each pass greedily
take batches of $p$ waiting blocks with no forbidden pair between
different blocks of a batch. Upon forming one, forbid all pairs
in its union for future batches. Bisect the batch and test the
two unions. On success match blocks arbitrarily across the halves,
saving their additive unions for the next size. On failure recurse
on the two halves separately. A block reached alone is returned
unmatched to the next pass at this size. Query any still unmatched
after $p$ passes individually. If a greedy batch cannot be filled,
query the incomplete batch and all blocks still waiting in that
pass individually, removing those rows.

Every failed cut certifies a distinct edge. Within a batch a pair
crosses only one tested cut and across batches it becomes forbidden.
A batch with $f$ failures has $2f+1$ recursion nodes and at most
$2f$ unmatched blocks. There are $O(m/p)$ failure-free batches
per request because each produces $p/2$ mergers. Unmatched blocks
charged individually after $p$ passes have been unmatched $p$ times
and contain at most $p$ rows each. Thus these costs are covered by
$O(m+e_G(X))$ for the sequence.

For incomplete batches a row participated in $O(p\log^2(2+m))$
batches, each with at most $p^2$ rows. A block therefore conflicts
with at most $O(p^4\log^2(2+m))$ other disjoint blocks. At a stall
every waiting block conflicts with one of fewer than $p$ chosen
blocks, leaving $O(p^6\log^2(2+m))$ rows including the chosen ones.
Over all sizes and passes per request this costs
$O(p^7\log^3(2+m))=O(m/\log(2+m))$. Completed blocks of size $p$
cost the same by coin weighing. Summation proves the claim.

\step{Finding the incidences}
Let $N=|Y|>0$, and denote the unknown degrees of the rows by
$\delta_x$. At each scale $a=1,2,4,\ldots$ take the $m_a$ unfinished
rows, using this same row set for all requests at that scale.
Reset their candidate sets to $C_x=Y$. In each round partition
$Y$ into $8a$ bins and request each bin. Remove from $C_x$ all
bins with zero answer for $x$. Freeze any set of size at most
$64a$, even initially. At the end of the scale check each frozen
set individually, finishing those rows. At $64a\ge N$ no rounds
are needed.

With $s_x=|C_x|$, choose the bins $P_i$ in a round so that
\[
       \sum_{x\ \mathrm{unfrozen}}\frac1{s_x}
           \sum_{i=1}^{8a}\left(|C_x\cap P_i|-\frac{s_x}{8a}\right)^2
                  \le m_a .
\]
Uniform independent allocation achieves this in expectation, each
row contributing $1-1/(8a)$. Place columns successively minimizing
conditional expectation. Only the weighted counts of pairs placed
in the same bin vary, and pairs still involving an unplaced column
have coincidence probability $1/(8a)$. The weights $1/s_x$ admit
a common denominator of at most $N^{m_a}$, so exact computation
takes polynomial time.

Except on at most $m_a/8$ rows per round the individual contribution
is at most eight. On such a good row any $a$ bins together contain
at most $s_x/8+\sqrt{8as_x}<s_x/2$ candidates by Cauchy--Schwarz
and $s_x>64a$. Thus if $\delta_x\le a$, a good round at least halves
its candidate set. After $2\lceil\log_2(2N/a)\rceil$ rounds an
unfinished row of this degree was exceptional in at least half of
them. Hence
\[
 m_{2a}\le m_a/4+|\{x:\delta_x>a\}|,\qquad
          \sum_a a m_a\le2|D|+8\sum_x\delta_x .
\]
For the second inequality sum the first with weights $2a$ and
use $\sum_{a<\delta_x}a\le2\delta_x$ over the scales.

If supports have size below $K$ and the forest of
Section~\ref{sec:guide} has height at most $L=\binom K2$, then
$e_G(X)\le L|X|$ by comparability. Group consecutive requests at
each scale into the sequences above, resetting forbidden pairs
between sequences. Including individual checks, the cost at scale
$a$ with $m=m_a>0$ is
\[
           O\left((1+L)ma
               \left(1+\frac{\log(2N/a)}{\log(2+m)}\right)\right).
\]
When $m\ge\sqrt{N/a}$ the ratio is bounded. Otherwise the extra
cost before the factor $1+L$ is $O(\sqrt{Na}\log(2N/a))$, summing
to $O(N)$ over the scales. This gives $O(K^3(n+1))$ queries.

\step{Enforcing the bound on failing inputs}
Stop if failures in a sequence exceed $Lm$, or if the sum of
$a m_a$, counted on entry to each scale, exceeds
$2|D|+8(K-1)N$. The accounting above also bounds a partial run,
since a partially tested batch with $f$ failures has at most
$2f+1$ tested nodes. If stopped, one of the two support or forest
bounds must fail. To find a circuit, bisect the larger of the rows
and columns and run the bounded learner on each resulting rectangle.
Omitting rows contracts basis labels, and omitting columns deletes
them, so supports simply restrict. If a child stops, descend into
it alone. Otherwise combine both lists to recover the full supports
at the stopped node, and exhibit a circuit by the violated bound
as in Section~\ref{sec:guide}. Sizes decrease geometrically up to
bounded cases handled directly. One minor rank costs one original
rank given the contracted basis size. This proves the claimed
query and time bounds, including extraction of a negative certificate.

\roomfor{9}
\marks\sectiontitles{References}


\begin{thebibliography}{99}
\fontsize{9.8}{11.45}\selectfont
\raggedright
\setlength{\itemsep}{2.5pt}
\interlinepenalty=10000
\bibitem{Alon} N. Alon, Combinatorial Nullstellensatz,
\emph{Combin. Probab. Comput.} \textbf{8} (1999), 7--29.
\doi{10.1017/S0963548398003411}.

\bibitem{AR} M. Aprile and R. Ronco,
Matroid connectedness and component decomposition: breaking the
quadratic barrier, \ax{2611.23624v1}.

\bibitem{BHJP} J. Balabán, P. Hliněný, J. Jedelský and K. Pekárková,
Measuring depth of matroids, \ax{2604.04896v3}.

\bibitem{BHJPplus} J. Balabán, P. Hliněný, J. Jedelský and K. Pekárková,
Branch-depth is a minor closure of contraction-deletion-depth for all
matroids, \ax{2612.20628v1}.

\bibitem{BS} J. E. Bonin and W. R. Schmitt, Splicing matroids,
\emph{European J. Combin.} \textbf{32} (2011), 722--744.
\doi{10.1016/j.ejc.2011.01.018}. \ax{0902.0034v2}.

\bibitem{BKKPS} M. Briański, M. Koutecký, D. Kráľ, K. Pekárková
and F. Schröder, Characterization of matrices with bounded Graver
bases and depth parameters and applications to integer programming,
\emph{Math. Program.} \textbf{208} (2024), 497--531.
\doi{10.1007/s10107-023-02048-x}.

\bibitem{BKL} M. Briański, D. Kráľ and A. Lamaison,
Closure property of contraction-depth of matroids,
\emph{J. Combin. Theory Ser. B} \textbf{175} (2025), 240--265.
\doi{10.1016/j.jctb.2025.07.006}. \ax{2311.01945v2}.

\bibitem{Bshouty} N. H. Bshouty,
\href{https://www.learningtheory.org/colt2009/papers/004.pdf}{Optimal
algorithms for the coin weighing problem with a spring scale},
in \emph{Proc. COLT} (2009).

\bibitem{CM} D. G. Cantor and W. H. Mills, Determination of a
subset from certain combinatorial properties, \emph{Canad. J. Math.}
\textbf{18} (1966), 42--48. \doi{10.4153/CJM-1966-007-2}.

\bibitem{CLSSW} D. Chakrabarty, Y. T. Lee, A. Sidford, S. Singla
and S. C.-w. Wong, Faster matroid intersection, in \emph{Proc. FOCS}
(2019), 1146--1168. \doi{10.1109/FOCS.2019.00072}. \ax{1911.10765v1}.

\bibitem{CL} D. Chakrabarty and H. Liao, Learning partitions using
rank queries, in \emph{Proc. FSTTCS}, LIPIcs \textbf{323} (2024),
16:1--16:14. \doi{10.4230/LIPIcs.FSTTCS.2024.16}.

\bibitem{Matrix} T. F. Chan, J. W. Cooper, M. Koutecký, D. Kráľ and
K. Pekárková, Matrices of optimal tree-depth and a row-invariant
parameterized algorithm for integer programming, \emph{SIAM J. Comput.}
\textbf{51} (2022), 664--700. \doi{10.1137/20M1353502}. \ax{1907.06688v5}.

\bibitem{Crapo} H. H. Crapo,
\href{https://nvlpubs.nist.gov/nistpubs/jres/69B/jresv69Bn1-2p55_A1b.pdf}{Single-element
extensions of matroids}, \emph{J. Res. Nat. Bur. Standards Sect. B}
\textbf{69B} (1965), 55--65. \doi{10.6028/jres.069B.003}.

\bibitem{Deodhar} V. V. Deodhar, On some geometric aspects of Bruhat
orderings. I. A finer decomposition of Bruhat cells,
\emph{Invent. Math.} \textbf{79} (1985), 499--511.
\doi{10.1007/BF01388520}.

\bibitem{DF} M. Deza and P. Frankl, A Helly type theorem for hypersurfaces,
\emph{J. Combin. Theory Ser. A} \textbf{45} (1987), 27--30.
\doi{10.1016/0097-3165(87)90043-4}.

\bibitem{GPP} J. Gajarský, K. Pekárková and M. Pilipczuk,
Obstructions and dualities for matroid depth parameters,
\ax{2501.09689v1}.

\bibitem{GL} P. Galashin and T. Lam, Positroids, knots, and
$q,t$-Catalan numbers, \emph{Duke Math. J.} \textbf{173} (2024),
2117--2195. \doi{10.1215/00127094-2023-0049}. \ax{2012.09745v3}.

\bibitem{GGW} J. Geelen, B. Gerards and G. Whittle,
Matroid $T$-connectivity, \emph{SIAM J. Discrete Math.} \textbf{20}
(2006), 588--596. \doi{10.1137/050634190}.

\bibitem{Higgs} D. A. Higgs, Strong maps of geometries,
\emph{J. Combin. Theory} \textbf{5} (1968), 185--191.
\doi{10.1016/S0021-9800(68)80054-7}.

\bibitem{JMRS} P. Jell, H. Markwig, F. Rincón and B. Schröter,
Moduli spaces of codimension-one subspaces in a linear variety and
their tropicalization, \emph{Electron. J. Combin.} \textbf{29} (2022),
no.~2, \#P2.31. \doi{10.37236/10674}.

\bibitem{JP} R. Jurrius and R. Pellikaan, Truncation formulas for
invariant polynomials of matroids and geometric lattices,
\emph{Math. Comput. Sci.} \textbf{6} (2012), 121--133.
\doi{10.1007/s11786-012-0118-5}.

\bibitem{KKLM} F. Kardoš, D. Kráľ, A. Liebenau and L. Mach,
First order convergence of matroids, \emph{European J. Combin.}
\textbf{59} (2017), 150--168. \doi{10.1016/j.ejc.2016.08.005}. \ax{1501.06518v3}.

\bibitem{Knutson} A. Knutson, Schubert calculus and shifting of
interval positroid varieties, \ax{1408.1261v1}.

\bibitem{KLS} A. Knutson, T. Lam and D. E. Speyer,
Positroid varieties: juggling and geometry, \emph{Compos. Math.}
\textbf{149} (2013), 1710--1752.
\doi{10.1112/S0010437X13007240}. \ax{1111.3660v1}.

\bibitem{KLSproj} A. Knutson, T. Lam and D. E. Speyer,
Projections of Richardson varieties, \emph{J. Reine Angew. Math.}
\textbf{687} (2014), 133--157.
\doi{10.1515/crelle-2012-0045}. \ax{1008.3939v2}.

\bibitem{KO} T. Korhonen and S.-i. Oum,
Branch-width of connectivity functions is fixed-parameter tractable,
accepted for FOCS 2026. \ax{2601.04756v2}.

\bibitem{KNS} M. Kundu, S. Nandi and S. Saurabh,
When elements fail: weighted fault-tolerant matroid bases,
\ax{2611.16333v1}.

\bibitem{Lamboglia} S. Lamboglia, Tropical Fano schemes,
\emph{Bull. Lond. Math. Soc.} \textbf{54} (2022), 1249--1264.
\doi{10.1112/blms.12626}. \ax{1807.06283v2}.

\bibitem{Lindstrom} B. Lindström,
\href{https://real.mtak.hu/189070/1/cut_MATKUTINT_1964_1_-_2_pp195_-_207.pdf}{On
a combinatory detection problem I}, \emph{Publ. Math. Inst. Hungar.
Acad. Sci.} \textbf{9} (1964), 195--207.

\bibitem{Marcott} C. Marcott, Basis shape loci and the positive
Grassmannian, \ax{1904.13361v1}.

\bibitem{MR} R. J. Marsh and K. Rietsch, Parametrizations of flag
varieties, \emph{Represent. Theory} \textbf{8} (2004), 212--242.
\doi{10.1090/S1088-4165-04-00230-4}. \ax{math/0307017v2}.

\bibitem{Nguyen} H. L. Nguyễn, A note on Cunningham's algorithm
for matroid intersection, \ax{1904.04129v1}.

\bibitem{Serre} J.-P. Serre,
\href{https://www.numdam.org/item/AST_1991__198-199-200__351_0.pdf}{Lettre
à M. Tsfasman}, \emph{Astérisque} \textbf{198--200} (1991), 351--353.

\bibitem{Wahlstrom} M. Wahlström,
Representative set statements for delta-matroids and the Mader delta-matroid,
in \emph{Proc. SODA 2024}, 780--810.
\doi{10.1137/1.9781611977912.31}. \ax{2306.03605v2}.

\bibitem{Oracle} L. Wolff, Computing contraction$^*$-depth with an
independence oracle, 50-page manuscript,
\href{https://hexagonmath.org/pdf/2612.06121v1}{Hexagon 2612.06121v1}.

\bibitem{Packing} L. Wolff, Kernels and counting for circuit packing
below the corank,
\href{https://hexagonmath.org/pdf/2612.07369v1}{Hexagon 2612.07369v1}.

\bibitem{Zhou} R. Zhou, Packing circuits below the corank: a kernel
for binary matroids and edge-disjoint bond packing, v1.0.0,
25 September 2026. \doi{10.5281/zenodo.22952618}.
\href{https://github.com/zhourong-bot/binary-matroid-circuit-packing/blob/e6ba9e4ebb1c05eafbcf1422c69586ec965e97e0/paper/main.tex}{Revision~\texttt{e6ba9e4}}.
\end{thebibliography}
\end{document}